\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue,
  pdftitle={The Chow Rank of the Determinant Exceeds 2 to the n-1},
  pdfauthor={Rongyu Xu},
  bookmarksnumbered=true
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\KK}{\overline{K}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\perm}{\operatorname{perm}}
\renewcommand{\det}{\operatorname{det}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Ann}{\operatorname{Ann}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\chow}{\operatorname{ChowRank}}
\newcommand{\bchow}{\underline{\operatorname{ChowRank}}}
\newcommand{\br}{\underline{R}}
\newcommand{\WR}{\operatorname{WR}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\Cmid}{C_{\mathrm{mid}}}
\newcommand{\Igen}{I_{\mathrm{gen}}}
\newcommand{\arxivlink}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\setlist[enumerate]{leftmargin=*,itemsep=2pt,topsep=3pt}
\setlist[itemize]{leftmargin=*,itemsep=2pt,topsep=3pt}
\title[The Chow Rank of the Determinant Exceeds $2^{n-1}$]{The Chow Rank of the Determinant Exceeds $2^{n-1}$}

\author{Rongyu Xu}
\address{Johns Hopkins University, Baltimore, MD 21218, USA}
\email{rxu37@jh.edu}

\date{20 December 2026}

\subjclass[2020]{15A15 (Primary); 14N07, 68Q17, 15A69, 13E10 (Secondary)}
\keywords{determinant, permanent, Chow rank, product rank, tensor rank, apolarity, Clifford algebra, rank-one evaluation}

\begin{document}

\begin{abstract}
How many products of $n$ linear forms are needed to write the $n\times n$
determinant $\det_n$ over a field $K$ of characteristic zero (its Chow rank
$\operatorname{ChowRank}_K(\det_n)$), allowing arbitrary mixing across rows
and columns as well as repeated or dependent factors? Whereas Glynn's signed
polarization expresses the permanent $\operatorname{perm}_n$ in $2^{n-1}$ such
products, classical partial-derivative flattenings give only
$\binom{n}{\lfloor n/2\rfloor}$ for both $\operatorname{perm}_n$ and $\det_n$.
We prove by an elementary single-operator telescope that for every $n\ge 2$,
$\operatorname{ChowRank}_K(\det_n)\ge
\lceil(\binom{2n}{n}-\binom{2n-2}{n-1})/\binom{n}{\lfloor n/2\rfloor}\rceil$,
which strictly exceeds $2^{n-1}$ for every $n\ge 3$ and is asymptotic to
$\frac{3}{2\sqrt{2}}\cdot 2^{n-1}\approx 1.06066\cdot 2^{n-1}$. Using a graded
true-quotient filtration and Boolean sign-flip averaging, we lift the bound to
$\sim\frac{3}{2}\cdot 2^{n-1}$ for all rank-one dominant decompositions (in
particular all multilinear tensor decompositions). At $n=4$, combining a Segre
classification of non-dominant subspaces with the equivariant
$\Lambda^2\otimes\Lambda^2$ projection yields
$\operatorname{ChowRank}_K(\det_4)\ge 10$ (and hence
$10\le\operatorname{ChowRank}_K(\det_4)\le 12$ with known $12$-term
decompositions). Finally, the same telescope bounds
$\operatorname{ChowRank}_K(\operatorname{perm}_n+\lambda\det_n)$
($n\ge 4$, $\lambda\neq 0$), the middle catalecticant locks all four exact and
border Chow and multilinear tensor ranks of the alternating-group permanent
$\operatorname{perm}_{A_4}$ at $12$, and a dual biaxial Clifford operator
explains why $\operatorname{perm}_n$ escapes the determinant bound.
\end{abstract}

\maketitle

\section{Introduction and Main Results}

In algebraic complexity theory, the determinant admits polynomial-size
arithmetic circuits, whereas the permanent is VNP-complete and is conjectured
to require superpolynomial-size arithmetic circuits; yet in shallow
sum-of-products models the roles reverse. Let $K$ be a field of characteristic zero, let
$X=(x_{rc})_{1\le r,c\le n}$ be an $n\times n$ matrix of commuting
indeterminates, and write $R_X=K[x_{rc}]$ and $S=K[\partial_{rc}]$, where
$S$ acts on $R_X$ by constant-coefficient differentiation (writing
$\partial^j f:=S_j\cdot f$ for the $j$-th order partial derivative space of
$f$). The \emph{ordinary
exact Chow rank} (or \emph{product rank}) $\chow_K(f)$ of a nonzero homogeneous
polynomial $f\in(R_X)_n$ is the least integer $m\ge 1$ such that
\[
  f \;=\; \sum_{i=1}^m \prod_{s=1}^n \ell_{is}(X)
\]
for nonzero linear forms $\ell_{is}\in(R_X)_1$, with no restriction on row or
column mixing, repeated factors, proportionality, or linear dependence. For
comparison, the \emph{border Chow rank} $\bchow_K(f)$ is the least $m$ such
that $[f]$ lies in the $m$-th secant variety of the Chow variety of completely
decomposable $n$-ics over an algebraic closure $\KK$; for a row-multilinear
form $f\in(R_X)_n$, the \emph{multilinear (row-pure) tensor rank} $R_K(f)$
restricts each factor $\ell_{is}$ to depend only on the $s$-th row of $X$ (and
$\br_K(f)$ is its border counterpart over $\KK$). These
four invariants satisfy
\[
  \bchow_K(f)\le \chow_K(f)\le R_K(f),\qquad
  \bchow_K(f)\le \br_K(f)\le R_K(f).
\]

For the permanent $\perm_n(X)=\sum_{\sigma\in S_n}\prod_{r=1}^n x_{r,\sigma(r)}$,
Glynn's signed polarization~\cite{Glynn} gives the exact upper bound
$\chow_K(\perm_n)\le R_K(\perm_n)\le 2^{n-1}$ for all $n\ge 2$, and equality
$\chow_K(\perm_n)=2^{n-1}$ is known for $2\le n\le 10$~\cite{IltenTeitler,XuP310}
and for all sufficiently large $n$~\cite{XuLargeN} (none of our proofs depend
on~\cite{XuP310,XuLargeN}). For the determinant
$\det_n(X)=\sum_{\sigma\in S_n}\operatorname{sgn}(\sigma)\prod_{r=1}^n x_{r,\sigma(r)}$,
however, no analogue of Glynn's $2^{n-1}$-term formula exists for $n\ge 3$. At $n=3$, Derksen
gave a $5$-term multilinear decomposition~\cite{Derksen} and Ilten--Teitler
proved via Fano schemes that $\chow_K(\det_3)=5 > 4=\chow_K(\perm_3)$~\cite{IltenTeitler}
(see~\cite{KrishnaMakam} for tensor rank over arbitrary fields). For $n\ge 4$,
classical lower bounds for unrestricted Chow rank fall far short of $2^{n-1}$:
\begin{itemize}
  \item \emph{Partial-derivative (catalecticant) flattenings}~\cite{NisanWigderson,Shafiei,Landsberg}
  count $\dim_K \partial^j\det_n = \binom{n}{j}^2$ against at most
  $\binom{n}{j}$ derivatives per product, yielding only
  $\chow_K(\det_n)\ge\binom{n}{\lfloor n/2\rfloor}\sim\sqrt{2/(\pi n)}\,2^n$,
  which cannot separate $\det_n$ from $\perm_n$ and falls below $2^{n-1}$
  already for $n\ge 3$.
  \item \emph{Waring-rank reductions}: Shafiei~\cite{Shafiei} proved that
  $\Ann_S(\det_n)$ is generated in degree~$2$ and derived the Waring rank lower
  bound $\WR(\det_n)\ge\frac{1}{2}\binom{2n}{n}$, and Derksen--Teitler~\cite{DerksenTeitler}
  sharpened this to $\WR(\det_n)\ge\binom{2n}{n}-\binom{2n-2}{n-1}$. Because
  every product of $n$ linear forms has Waring rank at most
  $2^{n-1}$~\cite{Fischer,CCG}, dividing by $2^{n-1}$ yields only
  \[
    \chow_K(\det_n)
    \;\ge\; \left\lceil\frac{\binom{2n}{n}-\binom{2n-2}{n-1}}{2^{n-1}}\right\rceil
    \;\sim\; \frac{3}{\sqrt{\pi n}}\,2^{n-1},
  \]
  again smaller than $2^{n-1}$ by a factor of $\Theta(\sqrt{n})$.
\end{itemize}
On the upper-bound side, Houston--Goucher--Johnston~\cite{HGJ} expressed $\det_n$
using the $n$-th Bell number of terms ($15$ at $n=4$ over $\ZZ$, dropping to
$12$ over $\mathbb{F}_2$), while Kim--Ju--Kim~\cite[Theorem~4.1]{KimJuKim} found
an explicit $12$-term decomposition at $n=4$ via sparse optimization and the
same authors generalized this symmetrically in~\cite{JuKimKim} over fields of
characteristic $\neq 2$ to $R_K(\det_n)\le n!/2^{\lfloor(n-2)/2\rfloor}$,
giving $\chow_K(\det_4)\le R_K(\det_4)\le 12$. For the multilinear
tensor alone, Han--Ju--Kim~\cite{HanJuKimBorder} recently settled the border
tensor rank $\br_{\CC}(\det_4)=12$ (answering Question~4.8 of~\cite{HanJuKimKoszul});
however, tensor-rank lower bounds restrict factors to individual rows or columns
and do not bound the unrestricted Chow rank $\chow_K(\det_4)$, where factors may
mix all $16$ matrix entries.

\subsection{Why a single rank-one operator breaks \texorpdfstring{\(2^{n-1}\)}{2 to the n-1}: the \texorpdfstring{\(n=3\)}{n=3} mechanism}

Before stating our theorems, the $3\times 3$ case makes the entire mechanism
transparent. Write $A(f):=S/\Ann_S(f)\cong\bigoplus_{j=0}^n \partial^j f$ for
the graded apolar algebra of $f$. For $f=\det_3$, the graded dimensions are
$(1,9,9,1)$, totaling $\dim_K A(\det_3)=\binom{6}{3}=20$, so the middle
catalecticant bound gives only $\lceil 9/3\rceil=3$.

Now pick a single rank-one differential operator
$L_{\alpha,\beta}=\sum_{r,c=1}^3 \alpha_r\beta_c\partial_{rc}$ with
$\alpha,\beta\in K^3\setminus\{0\}$. Because $A(\det_3)$ is naturally isomorphic
to the diagonal exterior algebra $\bigoplus_{j=0}^3 \Lambda^j K^3\otimes\Lambda^j K^3$,
the operator $L_{\alpha,\beta}$ acts on $A_j(\det_3)$ as
$(\alpha\wedge\cdot)\otimes(\beta\wedge\cdot)$, whose rank is
$\binom{2}{j}^2=(1,4,1)$ for $j=0,1,2$---summing to only $6=\binom{4}{2}$
instead of the maximum possible $1+9+1=11$. Thus $\dim_K\ker(L_{\alpha,\beta}|_{A(\det_3)})
= 20 - 6 = 14$. On the other hand, given any finite decomposition
$\det_3=\sum_{i=1}^m F_i$ with $F_i=\prod_{s=1}^3\ell_{is}$, we can choose one common
$(\alpha,\beta)\in K^3\times K^3$ so that $L_{\alpha,\beta}(\ell_{is})\neq 0$
for every factor. On each summand's apolar module $B(F_i)=S\cdot F_i$, the
Leibniz rule exhibits $B(F_i)$ as a $K[L_{\alpha,\beta}]$-subquotient of the
Boolean algebra $K[z_1,z_2,z_3]/(z_s^2)$ acted upon by the standard raising
operator $z_1+z_2+z_3$, whose total kernel dimension is $\binom{3}{1}=3$.
Telescoping along the coordinate sum map from the cyclic $S$-submodule
$W:=S\cdot(F_1,\dots,F_m)\subseteq\bigoplus_i B(F_i)$ onto $A(\det_3)$
forces $3m \ge 14$, hence $\chow_K(\det_3)\ge\lceil 14/3\rceil = 5 > 4 = 2^2$.
In short, replacing the Waring divisor $2^{n-1}$ by the Boolean middle binomial
$\binom{n}{\lfloor n/2\rfloor}$ gains a factor of $\Theta(\sqrt{n})$ and lifts
the resulting lower bound strictly past $2^{n-1}$ for
every $n\ge 3$.

\subsection{Statements of the main theorems}

Throughout the paper, set $G_n:=2^{n-1}$, $C_j:=\binom{n}{j}$,
$d_j:=\binom{n-1}{j}$, and $\Cmid:=\binom{n}{\lfloor n/2\rfloor}$. All proofs
in Sections~\ref{sec:single}--\ref{sec:clifford} and Appendices~\ref{sec:mixed}--\ref{sec:script} are computer-free and
self-contained (using only standard projective-geometry facts on linear spaces
in the Segre variety and quadric surfaces in Lemma~\ref{lem:segre}).

\begin{theorem}[Unconditional separation \(\chow_K(\det_n)>2^{n-1}\)]\label{thm:alln-det}
Let $K$ be any field of characteristic zero and let $n\ge 2$. Then
\begin{equation}\label{eq:thm1-bound}
  \chow_K(\det_n)
  \;\ge\; \left\lceil\frac{\binom{2n}{n}-\binom{2n-2}{n-1}}{\binom{n}{\lfloor n/2\rfloor}}\right\rceil
  \;=\; \left\lceil\frac{3n-2}{4n-2}\cdot\frac{\binom{2n}{n}}{\binom{n}{\lfloor n/2\rfloor}}\right\rceil.
\end{equation}
In particular:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item $\chow_K(\det_n) > 2^{n-1}$ for every $n\ge 3$, recovering
  $\chow_K(\det_3)=5$ (combined with~\cite{Derksen}) and yielding $\chow_K(\det_4)\ge 9$;
  \item for all $n\ge 4$,
  \[
    \frac{\chow_K(\det_n)}{2^{n-1}}
    \;>\; \frac{3n-2}{4n-2}\sqrt{2}
    \;\ge\; \frac{5\sqrt{2}}{7} \;>\; 1.01015,
  \]
  and the ratio of the right-hand side of~\eqref{eq:thm1-bound} to $2^{n-1}$
  converges to $\frac{3}{2\sqrt{2}}\approx 1.06066$ as $n\to\infty$.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:alln-det} uses a single fixed rank-one operator across all
degrees. Can we strengthen the ratio from $\frac{3}{2\sqrt{2}}$ toward
$\frac{3}{2}$ by letting the rank-one operator vary across the rank-one cone
$\mathcal{C}_2(\det_n):=\{L_{\alpha,\beta}=\sum_{r,c=1}^n\alpha_r\beta_c\partial_{rc}:\alpha,\beta\in K^n\setminus\{0\}\}$
(the punctured determinantal cone of nonzero rank-one operators cut out by
$2\times 2$ minors in $S_1$) in a graded
filtration? For a nonzero product $F_i=\prod_{s=1}^n \ell_{is}(X)$ with factor
coefficient matrices $M_{i1},\dots,M_{in}\in K^{n\times n}$, consider the
\emph{rank-one evaluation map}
\[
  \Phi_i : K^n\times K^n \longrightarrow K^n,\qquad
  (\alpha,\beta)\longmapsto \big(\alpha^T M_{i1}\beta,\,\dots,\,\alpha^T M_{in}\beta\big).
\]
We call $F_i$ \emph{rank-one dominant} if the Zariski closure
$\mathcal{V}_i:=\overline{\im(\Phi_i)}\subseteq\KK^n$ equals all of $\KK^n$
(since $K$ is infinite, $\overline{\Phi_i(K^n\times K^n)}=\overline{\Phi_i(\KK^n\times\KK^n)}$).
Every row-pure (multilinear, on distinct rows) product, column-pure (on distinct
columns) product, diagonal product, and every product whose $n$ factor coefficient
matrices are linearly independent and span a rank-one dominant subspace is rank-one dominant.

\begin{theorem}[Rank-one dominant and multilinear tensor rank lower bound]\label{thm:dominant}
Let $K$ be any field of characteristic zero and let $n\ge 2$. Define
\begin{equation}\label{eq:phi-star}
  \Phi^*(n)
  \;:=\; 2^n - \sum_{j=0}^{n-1}\frac{\binom{n-1}{j}^2}{\min\big(\binom{n}{j},\binom{n}{j+1}\big)}
  \;=\; \left(\frac{3}{2}-\frac{1}{2n}\right)2^{n-1} -
  \begin{cases}
    \dfrac{1}{4}\binom{n}{n/2}, & 2\mid n,\\[6pt]
    \dfrac{n-1}{2n}\binom{n-1}{(n-1)/2}, & 2\nmid n.
  \end{cases}
\end{equation}
If $\det_n=\sum_{i=1}^m F_i$ is any decomposition whose summands $F_1,\dots,F_m$
are all rank-one dominant, then $m\ge\lceil\Phi^*(n)\rceil$. In particular, the
multilinear tensor rank satisfies
\[
  R_K(\det_n)\;\ge\;\lceil\Phi^*(n)\rceil,\qquad
  \lim_{n\to\infty}\frac{\Phi^*(n)}{2^{n-1}} \;=\; \frac{3}{2}.
\]
\end{theorem}

At $n=4$, $\Phi^*(4)=\frac{19}{2}$, so Theorem~\ref{thm:dominant} yields
$m\ge 10$ for rank-one dominant decompositions, whereas Theorem~\ref{thm:alln-det}
yields only $\chow_K(\det_4)\ge 9$ for unrestricted decompositions. The gap
between $9$ and $10$ is not an oversight: as Proposition~\ref{prop:lp-barrier}
proves, \emph{every} decoupled weighted single-parent filtration bound at $n=4$
is capped sharply at $9$ because height-$4$ $U_2\otimes V_2$-block summands
($\dim U_2=\dim V_2=2$) carry a positive $\gamma^*$-defect of up to $\frac{1}{12}$. By classifying all non-dominant
subspaces of $\KK^{4\times 4}$ via the Segre variety, bounding every low-height
and $U_2\otimes V_2$ summand uniformly, and coupling the filtration with the
$\GL_4\times\GL_4$-equivariant projection onto $\Lambda^2\otimes\Lambda^2$ on
the same decomposition, we break the decoupled barrier of~$9$.

\begin{theorem}[Unrestricted Chow rank of \(\det_4\)]\label{thm:det4}
For every field $K$ of characteristic zero, the unrestricted ordinary exact
Chow rank of the $4\times 4$ determinant satisfies
\begin{equation}\label{eq:det4-bounds}
  10 \;\le\; \chow_K(\det_4) \;\le\; 12.
\end{equation}
\end{theorem}

The upper bound $12$ in~\eqref{eq:det4-bounds} is given by the explicit
$12$-term multilinear decomposition of Kim--Ju--Kim~\cite[Theorem~4.1]{KimJuKim}
and Ju--Kim--Kim~\cite{JuKimKim} over every field of characteristic $\neq 2$;
our contribution is the unconditional lower bound $\chow_K(\det_4)\ge 10$.
At higher orders $n=4k$ and $n=6$, Proposition~\ref{prop:gen-obstructions}
identifies explicit non-dominant positive-defect summands (including
$B_{2\times 2}^{\otimes k}$, $B_{2\times 2k}$, and the $6$-cycle product
$x_{11}x_{12}x_{22}x_{23}x_{33}x_{31}$), showing precisely where the naive
zero-defect hypothesis breaks down in general dimension.

Applying the single-operator telescope to linear combinations
$\perm_n+\lambda\det_n$ ($n\ge 4$, $\lambda\in K^\times$) improves on middle
catalecticants for every $n\ge 5$, while at $n=4$ the middle catalecticant
already matches the $12$-monomial definition of the alternating-group permanent
$\perm_{A_4}(X):=\sum_{\sigma\in A_4}\prod_{r=1}^4 x_{r,\sigma(r)}=\frac{1}{2}(\perm_4+\det_4)$
to lock all four of its exact and border ranks at $12$ (proved in Appendix~\ref{sec:mixed}).

\begin{theorem}[Mixed forms \(\perm_n+\lambda\det_n\) and exact four-rank equality for \(\perm_{A_4}\)]\label{thm:mixed}
Let $K$ be any field of characteristic zero, $n\ge 4$, and $\lambda\in K^\times$.
Then
\begin{equation}\label{eq:mixed-bound}
  \chow_K(\perm_n+\lambda\det_n)
  \;\ge\; \left\lceil\frac{\binom{2n}{n}-\binom{2n-2}{n-1}}{\Cmid}
  + \Cmid - \frac{4n-2}{\Cmid}\right\rceil.
\end{equation}
Moreover, for the $4\times 4$ alternating-group permanent $\perm_{A_4}$, all
four rank invariants coincide:
\[
  \bchow_K(\perm_{A_4}) \;=\; \chow_K(\perm_{A_4}) \;=\; \br_K(\perm_{A_4}) \;=\; R_K(\perm_{A_4}) \;=\; 12.
\]
\end{theorem}

Finally, why does the same mechanism separate the determinant from the
permanent for all $n\ge 3$, proving $\chow_K(\det_n)>2^{n-1}$ while
$\chow_K(\perm_n)\le 2^{n-1}$? For $\det_n$, the rank-one cone
$\mathcal{C}_2(\det_n)$ is a commutative $(2n-1)$-dimensional cone of operators
whose action on $A(\det_n)$ has rank $d_j^2$, forcing every summand's kernel
dimension to be at most $\Cmid$ for a common generic nonvanishing operator. For $\perm_n$, the scalar differential
operators lack the alternating signs needed to drop the rank to $d_j^2$, so
one must lift $L_{\alpha,\beta}$ to a noncommutative \emph{biaxial Clifford
operator}
\[
  D_{\alpha,\beta} \;=\; \sum_{r,c=1}^n \alpha_r\beta_c(\Gamma_r\Delta_c)\otimes\partial_{rc}
\]
with invertible Clifford generators $\Gamma_r,\Delta_c$ over $K(\sqrt{-1})$.
Denoting by $\kappa_D(F_i)$ the generic normalized kernel dimension of
$D_{\alpha,\beta}$ on $B(F_i)\otimes\mathbb{K}^b$ (where $\mathbb{K}^b$ is the
$b$-dimensional spinor space over the rational function field
$\mathbb{K}=K(\sqrt{-1})(\alpha,\beta)$, defined precisely in
Section~\ref{sec:clifford}), we prove that $\kappa_D(F_i)\le 2^{n-1}$
universally, explain how noncommutativity inflates $\kappa_D(F_i)$ from $\Cmid$
up to $2^{n-1}$ (even for non-Glynn row-pure products whose anticommutation
graph is empty), and deduce a quantitative structural constraint on every
short decomposition of $\perm_n$.

\begin{theorem}[Biaxial Clifford ceiling and forced inflated-kernel count for \(\perm_n\)]\label{thm:clifford}
Let $K$ be any field of characteristic zero and $n\ge 3$. For every nonzero
product $F_i=\prod_{s=1}^n \ell_{is}$, one has $\kappa_D(F_i)\le 2^{n-1}$, and
if some matrix variable $x_{r_0 c_0}$ appears with nonzero coefficient in
$k\ge 1$ factors then $\kappa_D(F_i)\le 2^{n-k}\binom{k}{\lfloor k/2\rfloor}$.
In any unrestricted decomposition $\perm_n=\sum_{i=1}^m F_i$:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item $\sum_{i=1}^m \kappa_D(F_i)\ge\binom{2n}{n}-\binom{2n-2}{n-1}$; in
  particular, if every summand satisfies the baseline bound
  $\kappa_D(F_i)\le\Cmid$, then $m>2^{n-1}$;
  \item if $m\le 2^{n-1}$, then the number
  $m_>(n):=|\{i:\kappa_D(F_i)>\Cmid\}|$ of inflated-kernel summands satisfies
  \begin{equation}\label{eq:forced-count}
    m_>(n)
    \;\ge\; \left\lceil\frac{\binom{2n}{n}-\binom{2n-2}{n-1}-2^{n-1}\Cmid}{2^{n-1}-\Cmid}\right\rceil
    \;\sim\; \frac{3-2\sqrt{2}}{\sqrt{\pi n}}\,2^{n-1} \qquad (n\to\infty).
  \end{equation}
\end{enumerate}
\end{theorem}

Table~\ref{tab:values} collects the explicit integer lower bounds produced by
Theorems~\ref{thm:alln-det}--\ref{thm:clifford} for $2\le n\le 12$.

\begin{table}[ht]
\centering
\caption{Explicit integer bounds from Theorems~\ref{thm:alln-det}--\ref{thm:clifford} for $2\le n\le 12$, compared with Glynn's upper bound $G_n=2^{n-1}$ for $\perm_n$ and the classical catalecticant bound $\Cmid=\binom{n}{\lfloor n/2\rfloor}$.}\label{tab:values}
\medskip
\small
\begin{tabular}{@{}rrrrrrrrrrrr@{}}
\toprule
$n$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ & $10$ & $11$ & $12$ \\
\midrule
$\Cmid=\binom{n}{\lfloor n/2\rfloor}$ & $2$ & $3$ & $6$ & $10$ & $20$ & $35$ & $70$ & $126$ & $252$ & $462$ & $924$ \\
$G_n=2^{n-1}$ ($\perm_n$) & $2$ & $4$ & $8$ & $16$ & $32$ & $64$ & $128$ & $256$ & $512$ & $1024$ & $2048$ \\
Thm.~\ref{thm:alln-det} ($\chow_K(\det_n)$) & $2$ & $5$ & $9$ & $19$ & $34$ & $72$ & $135$ & $284$ & $541$ & $1128$ & $2164$ \\
Thm.~\ref{thm:det4} ($\det_4$ sharpened) & -- & -- & $10$ & -- & -- & -- & -- & -- & -- & -- & -- \\
Thm.~\ref{thm:dominant} ($\lceil\Phi^*(n)\rceil$, $R_K(\det_n)$) & $2$ & $5$ & $10$ & $20$ & $41$ & $83$ & $167$ & $339$ & $680$ & $1375$ & $2756$ \\
Thm.~\ref{thm:mixed} ($\perm_n+\lambda\det_n$) & -- & -- & $12$ & $27$ & $53$ & $106$ & $205$ & $410$ & $793$ & $1589$ & $3088$ \\
Thm.~\ref{thm:clifford} ($m_>(n)$ for $\perm_n$) & -- & $2$ & $1$ & $4$ & $3$ & $10$ & $9$ & $27$ & $28$ & $85$ & $95$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Organization of the paper and quick notation guide}

The rest of the paper is organized as follows.
\begin{itemize}
  \item \emph{Section~\ref{sec:single}} develops the single-operator rank-one
  telescope: the Boolean subquotient kernel bound
  (Lemma~\ref{lem:leibniz-ker}), the cyclic-module telescoping inequality
  (Proposition~\ref{prop:single-telescope}), and the proof of
  Theorem~\ref{thm:alln-det}.
  \item \emph{Section~\ref{sec:filtration}} passes from a single fixed
  operator to a graded true-quotient filtration of $A(\det_n)$
  (Lemma~\ref{lem:filtration}) paired with Boolean hypercube sign-flip
  averaging (Lemma~\ref{lem:signflip}), proving Theorem~\ref{thm:dominant} and
  establishing the sharp decoupled barrier of~$9$ at $n=4$
  (Proposition~\ref{prop:lp-barrier}).
  \item \emph{Section~\ref{sec:det4}} breaks the decoupled barrier at $n=4$
  and proves Theorem~\ref{thm:det4} by combining a Segre classification of
  non-dominant subspaces (Lemma~\ref{lem:segre}), uniform defect bounds
  for low-height and $U_2\otimes V_2$ summands (Lemmas~\ref{lem:low-height}
  and~\ref{lem:u2v2-cap}), and the equivariant $\Lambda^2\otimes\Lambda^2$
  projection $\pi_\Lambda$.
  \item \emph{Section~\ref{sec:clifford}} introduces the dual biaxial Clifford
  operator $D_{\alpha,\beta}$ for $\perm_n$, proves the universal kernel
  ceiling and clique/free-module laws
  (Propositions~\ref{prop:clifford-cap} and~\ref{prop:clique-and-Br}),
  deduces Theorem~\ref{thm:clifford}, and discusses limitations and open problems.
  \item \emph{Appendix~\ref{sec:mixed}} applies the single-operator telescope to
  $\perm_n+\lambda\det_n$ and the middle catalecticant to $\perm_{A_4}$,
  proving Theorem~\ref{thm:mixed}.
  \item \emph{Appendix~\ref{sec:script}} establishes higher-order positive-defect
  obstructions at $n=4k$ and $n=6$ (Proposition~\ref{prop:gen-obstructions})
  and documents the optional standalone exact verification script.
\end{itemize}
For quick reference, Table~\ref{tab:notation} collects the recurring symbols
used throughout the paper.

\begin{table}[ht]
\centering
\caption{Quick reference for recurring notation.}\label{tab:notation}
\medskip
\small
\begin{tabular}{@{}ll@{}}
\toprule
Symbol & Meaning \\
\midrule
$R_X=K[x_{rc}]$, $S=K[\partial_{rc}]$ & Polynomial ring and constant-coefficient differential operators \\
$\partial^j f = S_j\cdot f$ & $j$-th order partial derivative space of $f$ \\
$A(f)=S/\Ann_S(f)$, $B(F)=S\cdot F$ & Graded apolar algebra of $f$; apolar module of a product $F$ \\
$G_n$, $C_j$, $d_j$, $\Cmid$ & $2^{n-1}$, $\binom{n}{j}$, $\binom{n-1}{j}$, and $\binom{n}{\lfloor n/2\rfloor}$ \\
$\chow_K(f)$, $\bchow_K(f)$ & Exact and border Chow (product) rank of $f$ \\
$R_K(f)$, $\br_K(f)$ & Exact and border multilinear (row-pure) tensor rank of $f$ \\
$L_{\alpha,\beta}$, $\mathcal{C}_2(\det_n)$ & Rank-one operator $\sum \alpha_r\beta_c\partial_{rc}$ and punctured rank-one cone \\
$\Phi_i:K^n\times K^n\to K^n$ & Rank-one evaluation map $(\alpha,\beta)\mapsto(\alpha^T M_{is}\beta)_{s=1}^n$ \\
$\Phi^*(n)$, $\Lambda_{\gamma^*}(B_i)$ & Uniform $\gamma^*$-weighted target bound and per-parent defect \\
$\pi_\Lambda$ & $\GL_4\times\GL_4$-equivariant projection onto $\Lambda^2\otimes\Lambda^2$ at $n=4$ \\
$D_{\alpha,\beta}$, $\kappa_D(F)$ & Biaxial Clifford operator and generic normalized kernel dimension \\
\bottomrule
\end{tabular}
\end{table}

\section{The Single-Operator Rank-One Telescope}\label{sec:single}

To bound $\chow_K(f)$ from below using a single differential operator $L\in S_1$,
we need two ingredients: an upper bound on the total kernel dimension of $L$ on
the apolar module $B(F)=S\cdot F$ of an arbitrary product $F=\prod_{s=1}^n\ell_s$
(allowing arbitrary linear dependencies and repeated factors), and a
telescoping inequality relating $\dim_K\ker(L|_W)$ to $\dim_K\ker(L|_{A(f)})$.
Both are completely elementary.

\begin{lemma}[Leibniz Boolean subquotient kernel bound]\label{lem:leibniz-ker}
Let $K$ be a field of characteristic zero, $n\ge 1$, and let
$F=\prod_{s=1}^n\ell_s\in(R_X)_n$ be any product of nonzero linear forms
$\ell_1,\dots,\ell_n\in(R_X)_1\setminus\{0\}$ (allowing repeated, proportional,
or dependent factors). Write $B(F):=S\cdot F=\bigoplus_{j=0}^n B_j(F)$ with
$B_j(F)=\partial^j F$. If $L\in S_1$ satisfies $c_s:=L(\ell_s)\neq 0$ for all
$1\le s\le n$, then the degree-$1$ endomorphism $L:B(F)\to B(F)$ (which sends
$B_j(F)\to B_{j+1}(F)$ and vanishes on $B_n(F)=K$) satisfies
\[
  \dim_K\ker\big(L:B(F)\to B(F)\big)
  \;=\; 1 + \sum_{j=0}^{n-1}\dim_K\ker\big(L|_{B_j(F)}\big)
  \;\le\; \binom{n}{\lfloor n/2\rfloor}.
\]
\end{lemma}

\begin{proof}
Let $E:=K[z_1,\dots,z_n]/(z_1^2,\dots,z_n^2)=\bigoplus_{j=0}^n E_j$ be the
graded Boolean algebra ($\deg z_s=1$, $\dim_K E_j=\binom{n}{j}$). Define a
$K$-algebra homomorphism $\theta:S\to E$ on generators by
$\theta(\partial_{rc}):=\sum_{s=1}^n \partial_{rc}(\ell_s)\,z_s$, and a
$K$-linear map $\Psi:E\to R_X$ on square-free monomials
$z_I:=\prod_{s\in I}z_s$ ($I\subseteq\{1,\dots,n\}$) by
$\Psi(z_I):=\prod_{s\notin I}\ell_s$. By the product rule and $z_s^2=0$,
\[
  \partial_{rc}\big(\Psi(z_I)\big)
  \;=\; \sum_{s\notin I}\partial_{rc}(\ell_s)\prod_{t\notin I\cup\{s\}}\ell_t
  \;=\; \Psi\big(\theta(\partial_{rc})\,z_I\big).
\]
Since $\theta$ is an algebra homomorphism, $\Psi(\theta(D)\,u)=D(\Psi(u))$ for
all $D\in S$ and $u\in E$. Setting $S':=\theta(S)\subseteq E$, we have
$\Psi(S')=S\cdot\Psi(1)=S\cdot F=B(F)$. Letting $L$ act on $E$ and $S'$ via
multiplication by $\theta(L)$ and on $B(F)$ via differentiation makes
$E\supseteq S'\twoheadrightarrow B(F)$ a chain of finite-dimensional
$K[L]$-modules.

For any linear endomorphism $\varphi:V\to V$ of a finite-dimensional vector
space, $\dim_K\ker(\varphi|_V)=\dim_K\coker(\varphi|_V)$. Restricting to a
$\varphi$-invariant subspace $S'\subseteq E$ cannot increase $\dim_K\ker$,
while passing to a $\varphi$-invariant quotient $S'\twoheadrightarrow B(F)$
induces a surjection $\coker(\varphi|_{S'})\twoheadrightarrow\coker(\varphi|_{B(F)})$
and therefore cannot increase $\dim_K\coker=\dim_K\ker$. Hence
\[
  \dim_K\ker\big(L|_{B(F)}\big)
  \;\le\; \dim_K\ker\big(\theta(L)|_{S'}\big)
  \;\le\; \dim_K\ker\big(\theta(L)|_E\big).
\]
Finally, since $c_s=L(\ell_s)\neq 0$ for all $s$, rescaling $\tilde{z}_s:=c_s z_s$
turns $T:=\theta(L)=\sum_{s=1}^n\tilde{z}_s$ into the standard Boolean
raising operator on $E\cong K[\tilde{z}_1,\dots,\tilde{z}_n]/(\tilde{z}_s^2)$.
We verify directly that $T$ has maximal rank between consecutive degrees (injective
from $E_j\to E_{j+1}$ for $j<n/2$, surjective for $j\ge n/2$). Because $T$ has
$\{0,1\}$-matrix entries in the basis of square-free monomials
$\tilde{z}_S:=\prod_{s\in S}\tilde{z}_s$ ($S\subseteq[n]$), its rank on each
layer $E_j\to E_{j+1}$ over any characteristic-zero field $K$ equals its rank
over $\QQ$. Equip $E_{\QQ}$ with the inner product $\langle\cdot,\cdot\rangle$
making $\{\tilde{z}_S:S\subseteq[n]\}$ orthonormal, and let
$T^*:=\sum_{s=1}^n\partial_{\tilde{z}_s}$ be the adjoint lowering operator
acting on the square-free standard representatives
($T^*(\tilde{z}_S)=\sum_{t\in S}\tilde{z}_{S\setminus\{t\}}$, so
$\langle Tu,v\rangle=\langle u,T^*v\rangle$). On every $\tilde{z}_S\in E_j$
($|S|=j$), all off-diagonal terms in $T^*T(\tilde{z}_S)$ and $TT^*(\tilde{z}_S)$
cancel identically, leaving $(T^*T-TT^*)(\tilde{z}_S)=(n-2j)\tilde{z}_S$, so for
every $v\in E_{j,\QQ}$,
\[
  \|Tv\|^2 \;=\; \langle T^*Tv,v\rangle \;=\; \langle TT^*v,v\rangle + (n-2j)\|v\|^2
  \;=\; \|T^*v\|^2 + (n-2j)\|v\|^2.
\]
Hence $j<n/2$ ($n-2j>0$) implies $Tv=0\Rightarrow v=0$ (injectivity of
$T:E_j\to E_{j+1}$), while $j\ge n/2$ gives
$\|T^*u\|^2=\|Tu\|^2+(2j+2-n)\|u\|^2\ge (2j+2-n)\|u\|^2$ for all
$u\in E_{j+1,\QQ}$, proving $T^*=T^{\mathsf{t}}:E_{j+1}\to E_j$ is injective and
therefore $T:E_j\to E_{j+1}$ is surjective. Consequently,
\[
  \dim_K\ker\big(\theta(L)|_E\big)
  \;=\; \binom{n}{n} + \sum_{j=0}^{n-1}\max(0,C_j-C_{j+1})
  \;=\; \binom{n}{\lfloor n/2\rfloor}. \qedhere
\]
\end{proof}

\begin{remark}[Necessity of nonvanishing factor evaluations]\label{rem:zero-slot}
The condition $L(\ell_s)\neq 0$ for all $s$ is essential. If $L$ annihilates
$k$ of the $n$ linear factors, then $\theta(L)$ acts only on the remaining
$n-k$ Boolean generators, raising the kernel dimension on $E$ to
$2^k\binom{n-k}{\lfloor(n-k)/2\rfloor}$. For instance, at $n=4$ with three
annihilated factors ($k=3$), the kernel dimension jumps to $2^3\binom{1}{0}=8>6=\binom{4}{2}$.
In particular, Lemma~\ref{lem:leibniz-ker} cannot be transferred directly to
border Chow rank: along a degeneration $F_i(t)$ as $t\to 0$, $L(\ell_{is}(0))$
may vanish and $\dim_K\ker(L)$ is upper semicontinuous rather than lower
semicontinuous.
\end{remark}

We now assemble Lemma~\ref{lem:leibniz-ker} into a general lower bound for any
homogeneous polynomial $f$ possessing a spanning cone of rank-dropping
operators.

\begin{proposition}[General single-operator telescoping bound]\label{prop:single-telescope}
Let $K$ be a field of characteristic zero, $f\in(R_X)_n\setminus\{0\}$, and let
$\mathcal{C}\subseteq S_1$ be a Zariski-irreducible cone not contained in any
proper linear hyperplane of $S_1$ (equivalently, $\Span_K\mathcal{C}=S_1$). Set
\[
  \rho_{\mathcal{C}}(f)
  \;:=\; \max_{L\in\mathcal{C}}\sum_{j=0}^{n-1}\rk\big(L:A_j(f)\to A_{j+1}(f)\big).
\]
Then
\begin{equation}\label{eq:single-telescope}
  \chow_K(f)
  \;\ge\; \left\lceil\frac{\dim_K A(f)-\rho_{\mathcal{C}}(f)}{\binom{n}{\lfloor n/2\rfloor}}\right\rceil.
\end{equation}
\end{proposition}

\begin{proof}
Let $f=\sum_{i=1}^m F_i$ be any exact decomposition with
$F_i=\prod_{s=1}^n\ell_{is}\neq 0$. Each $\ell_{is}\neq 0$ defines a nonzero
linear functional $L\mapsto L(\ell_{is})$ on $S_1$ whose zero locus is a proper
hyperplane; since $\mathcal{C}$ is irreducible and spans $S_1$ over the infinite
field $K$, there exists a single operator $L\in\mathcal{C}$ satisfying
$L(\ell_{is})\neq 0$ for all $1\le i\le m$ and $1\le s\le n$.

Consider the graded $S$-submodule
$W:=S\cdot(F_1,\dots,F_m)\subseteq\bigoplus_{i=1}^m B(F_i)$ and the coordinate
summation map $\Sigma:W\twoheadrightarrow S\cdot f=A(f)$, with kernel
$U:=\ker\Sigma=\bigoplus_{j=0}^n U_j$. Since $f\neq 0$, we have $U_0=0$, while
$\dim_K A_n(f)=1$ gives $\dim_K U_n=\dim_K W_n - 1$. Because $L(U_j)\subseteq U_{j+1}$
and $\Sigma(L(W_j))=L(A_j(f))$, we have for every $0\le j\le n-1$:
\[
  \rk(L|_{W_j})
  \;=\; \dim_K\big(L(W_j)\cap U_{j+1}\big) + \dim_K\Sigma\big(L(W_j)\big)
  \;\le\; \dim_K U_{j+1} + \rk(L|_{A_j(f)}).
\]
Combining this with rank--nullity
$\dim_K\ker(L|_{W_j})=\dim_K W_j - \rk(L|_{W_j})$ and
$\dim_K W_j=\dim_K U_j + \dim_K A_j(f)$ gives
\[
  \dim_K A_j(f) - \rk(L|_{A_j(f)})
  \;\le\; \dim_K\ker(L|_{W_j}) + \big(\dim_K U_{j+1} - \dim_K U_j\big).
\]
Summing from $j=0$ to $n-1$ telescopes $\sum_{j=0}^{n-1}(\dim_K U_{j+1}-\dim_K U_j)$
to $\dim_K U_n - \dim_K U_0 = \dim_K W_n - 1$. Adding $1=\dim_K A_n(f)$ to both
sides and noting that $W_n=\ker(L|_{W_n})$, we obtain
\[
  \dim_K A(f) - \rho_{\mathcal{C}}(f)
  \;\le\; \dim_K A(f) - \sum_{j=0}^{n-1}\rk(L|_{A_j(f)})
  \;\le\; \dim_K\ker(L|_W).
\]
Finally, $W$ is an $L$-invariant subspace of $\bigoplus_{i=1}^m B(F_i)$, so
Lemma~\ref{lem:leibniz-ker} yields
$\dim_K\ker(L|_W)\le\sum_{i=1}^m\dim_K\ker(L|_{B(F_i)})\le m\binom{n}{\lfloor n/2\rfloor}$.
Dividing by $\binom{n}{\lfloor n/2\rfloor}$ and taking ceilings proves~\eqref{eq:single-telescope}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:alln-det}]
Take the irreducible rank-one cone
\[
  \mathcal{C} \;:=\; \mathcal{C}_2(\det_n)
  \;=\; \Big\{L_{\alpha,\beta}=\sum_{r,c=1}^n\alpha_r\beta_c\partial_{rc}
  : \alpha,\beta\in K^n\setminus\{0\}\Big\} \;\subseteq\; S_1.
\]
This cone contains every coordinate derivative $\partial_{rc}$ (taking
$\alpha=e_r$, $\beta=e_c$) and is the polynomial image of the irreducible
Zariski-open subset $(K^n\setminus\{0\})\times(K^n\setminus\{0\})$, so
Proposition~\ref{prop:single-telescope} applies (directly, the finite product
$\prod_{i,s}(\alpha^T M_{is}\beta)$ is a nonzero polynomial on $K^n\times K^n$
and hence has a point with $\alpha,\beta\in K^n\setminus\{0\}$ over the
infinite field $K$).

As a graded $S$-module (see~\cite{Shafiei}), the apolar algebra $A(\det_n)$ is
isomorphic to the diagonal exterior algebra
\[
  A(\det_n) \;=\; \bigoplus_{j=0}^n A_j(\det_n)
  \;\cong\; \bigoplus_{j=0}^n \Lambda^j(K^n)\otimes_K \Lambda^j(K^n),
\]
where the basis vector $e_I\otimes e_J$ ($|I|=|J|=j$) corresponds to the
signed complementary $(n-j)\times(n-j)$ minor
$\varepsilon(I,J)\det(X_{I^c,J^c})$ with
$\varepsilon(I,J)=(-1)^{\sum_{a\in I}a+\sum_{b\in J}b}$, and $\partial_{rc}$ acts as
$(e_r\wedge\cdot)\otimes(e_c\wedge\cdot)$. Consequently, for every
$\alpha,\beta\in K^n\setminus\{0\}$ and every $0\le j\le n-1$,
\[
  L_{\alpha,\beta}|_{A_j(\det_n)}
  \;\cong\; (\alpha\wedge\cdot)|_{\Lambda^j(K^n)}\otimes(\beta\wedge\cdot)|_{\Lambda^j(K^n)}.
\]
Changing basis in $K^n$ so that $\alpha=e_1$ shows immediately that
$\rk(\alpha\wedge\cdot|_{\Lambda^j(K^n)})=\binom{n-1}{j}=d_j$, whence
$\rk(L_{\alpha,\beta}|_{A_j(\det_n)})=d_j^2$ identically on $\mathcal{C}$.
Therefore
\[
  \dim_K A(\det_n)=\sum_{j=0}^n\binom{n}{j}^2=\binom{2n}{n},\qquad
  \rho_{\mathcal{C}}(\det_n)=\sum_{j=0}^{n-1}\binom{n-1}{j}^2=\binom{2n-2}{n-1}.
\]
Using $\binom{2n-2}{n-1}=\frac{n}{4n-2}\binom{2n}{n}$, the numerator equals
$\frac{3n-2}{4n-2}\binom{2n}{n}$, and Proposition~\ref{prop:single-telescope}
gives~\eqref{eq:thm1-bound}.

To prove assertions~(1) and~(2), define
$g(n):=\binom{2n}{n}/(\binom{n}{\lfloor n/2\rfloor}2^{n-1})$. Direct
computation of adjacent ratios gives, for every $k\ge 1$,
\[
  \frac{g(2k+1)}{g(2k)} \;=\; \frac{(4k+1)(k+1)}{(2k+1)^2}
  \;=\; \frac{4k^2+5k+1}{4k^2+4k+1} \;>\; 1,
\]
\[
  \frac{g(2k+2)}{g(2k)} \;=\; \frac{(4k+1)(4k+3)}{4(2k+1)^2}
  \;=\; \frac{16k^2+16k+3}{16k^2+16k+4} \;<\; 1.
\]
By Stirling's formula, $\binom{2m}{m}\sim 4^m/\sqrt{\pi m}$, so
$\lim_{k\to\infty} g(2k)=\sqrt{2}$ (and hence $\lim_{n\to\infty} g(n)=\sqrt{2}$
since $g(2k+1)/g(2k)\to 1$). Because $\{g(2k)\}_{k\ge 1}$ decreases
strictly to $\sqrt{2}$ and $g(2k+1)>g(2k)$, we have $g(n)>\sqrt{2}$ for all
$n\ge 2$. For all $n\ge 4$,
\[
  2(3n-2)^2 - (4n-2)^2 \;=\; 2(n-2)^2 - 4 \;>\; 0,
\]
and $\frac{3n-2}{4n-2}$ increases strictly with $n$, whence
\[
  \frac{\binom{2n}{n}-\binom{2n-2}{n-1}}{\Cmid\cdot 2^{n-1}}
  \;=\; \frac{3n-2}{4n-2}\,g(n)
  \;>\; \frac{3n-2}{4n-2}\sqrt{2}
  \;\ge\; \frac{5\sqrt{2}}{7} \;>\; 1.01015,
\]
with limit $\frac{3}{4}\cdot\sqrt{2}=\frac{3}{2\sqrt{2}}\approx 1.06066$.
Finally, at $n=3$ we get $\lceil(20-6)/3\rceil=\lceil 14/3\rceil=5>4=2^2$, and
at $n=4$ we get $\lceil(70-20)/6\rceil=\lceil 25/3\rceil=9>8=2^3$.
\end{proof}

\section{Graded True-Quotient Filtrations and Dominant Decompositions}\label{sec:filtration}

Why does Theorem~\ref{thm:alln-det} stop at $\frac{3}{2\sqrt{2}}\cdot 2^{n-1}$
instead of $\frac{3}{2}\cdot 2^{n-1}$? In Proposition~\ref{prop:single-telescope},
each summand's total kernel dimension is bounded uniformly by $\Cmid$, which is
a single-operator ceiling coming from the PID structure of $K[L]$. To extract
stronger per-layer rank constraints, we pass from the coordinate sum map to a
graded filtration of $A(\det_n)$ into true ideal subquotients of the individual
apolar modules $B(F_i)$.

\begin{lemma}[Graded true-quotient filtration inequality]\label{lem:filtration}
Let $K$ be a field of characteristic zero, $n\ge 2$, and let
$\det_n=\sum_{i=1}^m F_i$ be any exact decomposition with nonzero products
$F_i=\prod_{s=1}^n\ell_{is}$ and apolar modules $B_i=S\cdot F_i$. Let
$w=(w_0,\dots,w_n)\in\RR_{\ge 0}^{n+1}$ with $w_n=1$, and let
$\eta=(\eta_0,\dots,\eta_{n-1})\in\RR_{>0}^n$. Define the target value and
per-parent defect
\[
  \Phi_{w,\eta}(n) \;:=\; \sum_{j=0}^n w_j C_j - \sum_{j=0}^{n-1}\eta_j d_j^2,
\]
\[
  \Lambda_{w,\eta}(B_i)
  \;:=\; \max_{\substack{X_j\subseteq B_{i,j}\;(0\le j\le n-1)\\
  N_t\subseteq B_{i,t}\;(1\le t\le n)\\
  J_{t-j}(\det_n)X_j\subseteq N_t\;(t\ge j+2)}}
  \left\{\sum_{j=0}^{n-1}w_j\frac{\dim_K X_j}{C_j}
  - \sum_{t=1}^n w_t\frac{\dim_K N_t}{C_t}
  - \sum_{j=0}^{n-1}\eta_j\,\rho_j(X_j,N_{j+1})\right\},
\]
where $J(\det_n):=\Ann_S(\det_n)$ and
$\rho_j(X_j,N_{j+1}):=\max_{L\in\mathcal{C}_2(\det_n)}\rk(L:X_j\to B_{i,j+1}/N_{j+1})$
(the expression takes finitely many values, so the maximum is attained).
Then
\begin{equation}\label{eq:master-filtration}
  m + \sum_{i=1}^m \Lambda_{w,\eta}(B_i) \;\ge\; \Phi_{w,\eta}(n).
\end{equation}
\end{lemma}

\begin{proof}
Set $W:=S\cdot(F_1,\dots,F_m)\subseteq\bigoplus_{i=1}^m B_i$ with coordinate
summation $\Sigma:W\twoheadrightarrow A(\det_n)$. Filter $W$ by the graded
$S$-submodules $W^i:=\{u\in W:u_1=\dots=u_i=0\}$ ($W=W^0\supseteq\dots\supseteq W^m=0$),
and put $U^i:=\Sigma(W^i)\subseteq A(\det_n)$, giving a filtration
$A(\det_n)=U^0\supseteq U^1\supseteq\dots\supseteq U^m=0$ by graded $S$-submodules
with successive quotients $H_i:=U^{i-1}/U^i$. Projection onto the $i$-th coordinate maps $W^{i-1}/W^i$ isomorphically onto a
graded $S$-submodule $V_i\subseteq B_i$ (corresponding to a homogeneous ideal
of $S/\Ann_S(F_i)$), and the induced surjection
$W^{i-1}/W^i\twoheadrightarrow H_i$ identifies $H_i\cong V_i/N_i$ for a
graded $S$-submodule $N_i\subseteq V_i\subseteq B_i$. Because $H_i$ is a
subquotient of $A(\det_n)=S/J(\det_n)$, we have $J(\det_n)\cdot V_i\subseteq N_i$,
and in particular $J_{t-j}(\det_n)V_{i,j}\subseteq N_{i,t}$ for all $t\ge j+2$.

Since $V_i$ and $N_i$ are $S$-submodules of $B_i$, any $L\in S_1$ satisfies
$L(N_{i,j})\subseteq N_{i,j+1}$ and $L(V_{i,j})\subseteq V_{i,j+1}\subseteq B_{i,j+1}$.
Hence the map $L:H_{i,j}\to H_{i,j+1}$ has the same image, and therefore the
same rank, as the composite $L:V_{i,j}\to B_{i,j+1}/N_{i,j+1}$. For each of the
finitely many pairs $(i,j)$, the locus of $L\in\mathcal{C}_2(\det_n)$ attaining
the maximum rank $\rho_j(V_{i,j},N_{i,j+1})$ is nonempty and Zariski-open in
the irreducible cone $\mathcal{C}_2(\det_n)$. Since $K$ is infinite, there
exists a single $L\in\mathcal{C}_2(\det_n)$ attaining
$\rk(L|_{H_{i,j}})=\rho_j(V_{i,j},N_{i,j+1})$ simultaneously for all $(i,j)$.

Choosing bases of $A_j(\det_n)$ and $A_{j+1}(\det_n)$ adapted to the
filtrations $\{U^i_j\}$ and $\{U^i_{j+1}\}$ puts $L:A_j(\det_n)\to A_{j+1}(\det_n)$
into block upper-triangular form with diagonal blocks $L|_{H_{i,j}}$. By
superadditivity of rank for block triangular matrices,
\[
  \sum_{i=1}^m \rho_j(V_{i,j},N_{i,j+1})
  \;=\; \sum_{i=1}^m \rk(L|_{H_{i,j}})
  \;\le\; \rk(L|_{A_j(\det_n)})
  \;=\; d_j^2 \qquad (0\le j\le n-1).
\]
At the same time, $\sum_{i=1}^m\dim_K H_{i,j}=\dim_K A_j(\det_n)=C_j^2$ for all
$0\le j\le n$. Multiplying the dimension identity by $w_j/C_j$, subtracting
$\eta_j$ times the rank inequality, and summing over $j$ gives
\[
  \Phi_{w,\eta}(n)
  \;=\; \sum_{j=0}^n w_j C_j - \sum_{j=0}^{n-1}\eta_j d_j^2
  \;\le\; \sum_{i=1}^m\left(\sum_{j=0}^n w_j\frac{\dim_K V_{i,j}-\dim_K N_{i,j}}{C_j}
  - \sum_{j=0}^{n-1}\eta_j\rho_j(V_{i,j},N_{i,j+1})\right).
\]
Because $F_i\neq 0$ has degree $n$ and $\operatorname{char}K=0$,
$\dim_K B_{i,n}=1$, so $w_n\dim_K V_{i,n}-w_0\dim_K N_{i,0}\le w_n=1$.
Re-indexing the $N_{i,t}$ sum therefore bounds the $i$-th summand above by
$1+\Lambda_{w,\eta}(B_i)$, proving~\eqref{eq:master-filtration}.
\end{proof}

Our primary choice of weights is the uniform \emph{$\gamma^*$-weighting}
$w_j\equiv 1$ and $\eta_j=1/\gamma_j^*$ with $\gamma_j^*:=\min(C_j,C_{j+1})$;
we abbreviate $\Phi^*(n):=\Phi_{\mathbf{1},1/\gamma^*}(n)$ and
$\Lambda_{\gamma^*}(B_i):=\Lambda_{\mathbf{1},1/\gamma^*}(B_i)$. The next lemma
shows that every rank-one dominant parent has zero $\gamma^*$-defect.

\begin{lemma}[Boolean hypercube sign-flip averaging]\label{lem:signflip}
Let $K$ be a field of characteristic zero, $n\ge 2$, and
$E:=K[z_1,\dots,z_n]/(z_1^2,\dots,z_n^2)=\bigoplus_{j=0}^n E_j$. For
$\lambda\in\{\pm 1\}^n$, let $M_{z(\lambda)}:E_j\to E_{j+1}$ denote
multiplication by $z(\lambda):=\sum_{s=1}^n\lambda_s z_s$. Then for every
$0\le j\le n-1$ and every pair of subspaces $V\subseteq E_j$ and
$N\subseteq E_{j+1}$,
\begin{equation}\label{eq:signflip}
  \EE_{\lambda\in\{\pm 1\}^n}\Big[\rk\big(M_{z(\lambda)}:V\to E_{j+1}/N\big)\Big]
  \;\ge\; \min(C_j,C_{j+1})\left(\frac{\dim_K V}{C_j}-\frac{\dim_K N}{C_{j+1}}\right).
\end{equation}
\end{lemma}

\begin{proof}
Since $V$ and $N$ are finite-dimensional, the coefficients of fixed bases of
$V$ and $N$ generate a finitely generated subfield $K_0\subseteq K$ over $\QQ$,
which admits an embedding $K_0\hookrightarrow\CC$. Dimensions and ranks are
invariant under field extension, so we may assume $K=\CC$ and equip each $E_j$
with the standard Hermitian inner product in which the monomial basis
$\{z_S:|S|=j\}$ is orthonormal.

For $\lambda\in\{\pm 1\}^n$, the diagonal involution
$U_\lambda(z_S):=(\prod_{s\in S}\lambda_s)z_S$ is unitary and satisfies
$M_{z(\lambda)}=U_\lambda M_{z(\mathbf{1})}U_\lambda^{-1}$. Write
$K_{\mathbf{1}}:=\ker(M_{z(\mathbf{1})}|_{E_j})$,
$I_{\mathbf{1}}:=\im(M_{z(\mathbf{1})}|_{E_j})$, and let
$K_\lambda=U_\lambda(K_{\mathbf{1}})$, $I_\lambda=U_\lambda(I_{\mathbf{1}})$.
For any linear operator $A$ on $E_j$, averaging $U_\lambda A U_\lambda^{-1}$
over $\lambda\in\{\pm 1\}^n$ kills every off-diagonal entry (for $S\neq T$,
$\EE_\lambda[\prod_{s\in S\triangle T}\lambda_s]=0$). Moreover, $K_{\mathbf{1}}$
and $I_{\mathbf{1}}$ are $S_n$-invariant, so the Hermitian orthogonal
projections $P_{K_{\mathbf{1}}}$ and $P_{I_{\mathbf{1}}}$ have constant
diagonal entries equal to $\dim K_{\mathbf{1}}/C_j$ and $\dim I_{\mathbf{1}}/C_{j+1}$.
Hence
\[
  \EE_\lambda[P_{I_\lambda}] \;=\; \frac{\dim I_{\mathbf{1}}}{C_{j+1}}\,\mathrm{id}_{E_{j+1}},\qquad
  \EE_\lambda[P_{K_\lambda}] \;=\; \frac{\dim K_{\mathbf{1}}}{C_j}\,\mathrm{id}_{E_j}.
\]
In addition, for any two subspaces $W_1,W_2$ of a Hermitian space, every
nonzero vector in $W_1\cap W_2$ is a $1$-eigenvector of the Hermitian positive
semidefinite contraction $P_{W_2}P_{W_1}P_{W_2}=(P_{W_1}P_{W_2})^*(P_{W_1}P_{W_2})$
(whose eigenvalues all lie in $[0,1]$), so
$\dim(W_1\cap W_2)\le\tr(P_{W_2}P_{W_1}P_{W_2})=\tr(P_{W_1}P_{W_2})$.

We now apply the maximal-rank property of $M_{z(\mathbf{1})}$ between consecutive degrees proved in
Lemma~\ref{lem:leibniz-ker}:
\begin{itemize}
  \item If $C_j\le C_{j+1}$, then $K_{\mathbf{1}}=0$ and $\dim I_{\mathbf{1}}=C_j$.
  For each $\lambda$,
  \[
    \rk\big(M_{z(\lambda)}:V\to E_{j+1}/N\big)
    \;=\; \dim V - \dim\big(M_{z(\lambda)}(V)\cap N\big)
    \;\ge\; \dim V - \dim(I_\lambda\cap N).
  \]
  Averaging yields
  $\EE_\lambda[\dim(I_\lambda\cap N)]\le\tr(\EE_\lambda[P_{I_\lambda}]P_N)=\frac{C_j}{C_{j+1}}\dim N$,
  giving $\EE_\lambda[\rk]\ge C_j(\frac{\dim V}{C_j}-\frac{\dim N}{C_{j+1}})$.
  \item If $C_j>C_{j+1}$, then $I_{\mathbf{1}}=E_{j+1}$ and
  $\dim K_{\mathbf{1}}=C_j-C_{j+1}$. For each $\lambda$,
  \[
    \rk\big(M_{z(\lambda)}:V\to E_{j+1}/N\big)
    \;\ge\; \dim V - \dim(K_\lambda\cap V) - \dim N.
  \]
  Averaging yields
  $\EE_\lambda[\dim(K_\lambda\cap V)]\le\frac{C_j-C_{j+1}}{C_j}\dim V$,
  giving $\EE_\lambda[\rk]\ge C_{j+1}(\frac{\dim V}{C_j}-\frac{\dim N}{C_{j+1}})$.
\end{itemize}
Both cases combine into~\eqref{eq:signflip}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dominant}]
We first verify the closed form~\eqref{eq:phi-star} for
$\Phi^*(n)=2^n-\sum_{j=0}^{n-1}d_j^2/\min(C_j,C_{j+1})$, writing
$k:=\lfloor n/2\rfloor$. For $0\le j<k$ we have $\min(C_j,C_{j+1})=C_j$ and
$d_j^2/C_j=\frac{n-j}{n}d_j$; for $k\le j\le n-1$ we have
$\min(C_j,C_{j+1})=C_{j+1}$ and $d_j^2/C_{j+1}=\frac{j+1}{n}d_j$.
\begin{itemize}
  \item If $n=2k$ is even, symmetry gives
  $\sum_{j=0}^{2k-1}d_j^2/\min(C_j,C_{j+1})=2\sum_{j=0}^{k-1}\frac{2k-j}{2k}\binom{2k-1}{j}$.
  Using $\sum_{j=0}^{k-1}\binom{2k-1}{j}=2^{2k-2}$ and
  \[
    \sum_{j=1}^{k-1}j\binom{2k-1}{j}
    \;=\; (2k-1)\sum_{r=0}^{k-2}\binom{2k-2}{r}
    \;=\; \frac{2k-1}{2}\left(2^{2k-2}-\binom{2k-2}{k-1}\right)
  \]
  together with $\frac{2k-1}{2k}\binom{2k-2}{k-1}=\frac{1}{4}\binom{2k}{k}$, we
  obtain $\Phi^*(2k)=\frac{6k-1}{4k}2^{2k-1}-\frac{1}{4}\binom{2k}{k}$.
  \item If $n=2k+1$ is odd, the middle term $j=k$ contributes
  $d_k^2/C_k=\frac{k+1}{2k+1}\binom{2k}{k}$, and the remaining two symmetric
  halves contribute $2\sum_{j=0}^{k-1}\frac{2k+1-j}{2k+1}\binom{2k}{j}$.
  Substituting $\sum_{j=0}^{k-1}\binom{2k}{j}=\frac{1}{2}(2^{2k}-\binom{2k}{k})$
  and $\sum_{j=1}^{k-1}j\binom{2k}{j}=2k(2^{2k-2}-\binom{2k-1}{k-1})$ yields
  $\Phi^*(2k+1)=\frac{3n-1}{2n}2^{n-1}-\frac{n-1}{2n}\binom{n-1}{k}$.
\end{itemize}
In both parities, $\binom{n}{\lfloor n/2\rfloor}=O(2^n/\sqrt{n})$, so
$\Phi^*(n)/2^{n-1}\to\frac{3}{2}$.

Now let $\det_n=\sum_{i=1}^m F_i$ with every $F_i$ rank-one dominant. Because
$\overline{\im(\Phi_i)}=\KK^n$, the linear forms $\ell_{i1},\dots,\ell_{in}$
must be linearly independent, so $B_i\cong E=K[z_1,\dots,z_n]/(z_s^2)$. Since
$\im(\Phi_i)$ is Zariski-dense in $\KK^n$, for every pair of subspaces
$X_j\subseteq E_j$ and $N_{j+1}\subseteq E_{j+1}$, the maximum rank
$\rho_j(X_j,N_{j+1})=\max_{(\alpha,\beta)}\rk(M_{z(\Phi_i(\alpha,\beta))}:X_j\to E_{j+1}/N_{j+1})$
equals $\max_{v\in\KK^n}\rk(M_{z(v)}:X_j\to E_{j+1}/N_{j+1})$ (rank is lower
semicontinuous), which is at least the average over $\lambda\in\{\pm 1\}^n$.
By Lemma~\ref{lem:signflip},
\[
  \frac{\rho_j(X_j,N_{j+1})}{\min(C_j,C_{j+1})}
  \;\ge\; \frac{\dim_K X_j}{C_j} - \frac{\dim_K N_{j+1}}{C_{j+1}}
  \qquad (0\le j\le n-1).
\]
Summing over $j=0,\dots,n-1$ shows that every term inside the maximum
defining $\Lambda_{\gamma^*}(B_i)$ is nonpositive, while $X_j=0, N_t=0$ attains
$0$; thus $\Lambda_{\gamma^*}(B_i)=0$ for every $i$. Lemma~\ref{lem:filtration}
immediately gives $m\ge\Phi^*(n)$. Finally, every row-pure product $F_i$ has
$M_{is}=e_s v_{is}^T$ ($v_{is}\neq 0$), so $\Phi_i(\alpha,\beta)_s=\alpha_s(v_{is}^T\beta)$;
fixing $\beta$ with all $v_{is}^T\beta\neq 0$ lets $\alpha$ sweep out all of
$K^n$, so every multilinear tensor decomposition is rank-one dominant and
$R_K(\det_n)\ge\lceil\Phi^*(n)\rceil$.
\end{proof}

Why does Theorem~\ref{thm:dominant} not immediately imply
$\chow_K(\det_4)\ge\lceil\Phi^*(4)\rceil=\lceil 19/2\rceil=10$ for unrestricted
decompositions? The obstruction is the $2\times 2$-block summand
$B_{2\times 2}:=x_{11}x_{12}x_{21}x_{22}$. Its rank-one evaluations satisfy
$v_{11}v_{22}=v_{12}v_{21}$, so the evaluation cone
$\mathcal{V}=\{v_1v_4=v_2v_3\}$ intersects $\{\pm 1\}^4$ only in the even-parity
subgroup $H=\{\lambda\in\{\pm 1\}^4:\lambda_1\lambda_2\lambda_3\lambda_4=1\}$.
Averaging $P_{I_\lambda}$ over $H$ produces eigenvalues $(1,1,1,\frac{1}{3},\frac{1}{3},\frac{1}{3})$
on $E_2$, with $N_2=\langle z_1z_4-z_2z_3\rangle$ lying in the $1$-eigenspace
(so $\rho_1(E_1,N_2)=3<4$ and $\Lambda_{\gamma^*}(B_{2\times 2})\ge 1-\frac{1}{6}-\frac{3}{4}=\frac{1}{12}$).
Before breaking past $9$ in Section~\ref{sec:det4}, we show that no choice of
decoupled filtration weights $(w,\eta)$ alone can overcome this obstruction.

\begin{proposition}[Sharp decoupled barrier at \(n=4\)]\label{prop:lp-barrier}
At $n=4$, let $(w,\eta)\in\RR_{\ge 0}^5\times\RR_{>0}^4$ with $w_4=1$ be any
filtration weights, and set
$\Lambda:=\max\{\Lambda_{w,\eta}(B(\mathrm{diag})),\Lambda_{w,\eta}(B(B_{2\times 2}))\}\ge 0$,
where $\mathrm{diag}=x_{11}x_{22}x_{33}x_{44}$ and
$B_{2\times 2}=x_{11}x_{12}x_{21}x_{22}$. Then
\[
  \Phi_{w,\eta}(4) \;=\; 1 + w_0 + 4w_1 + 6w_2 + 4w_3 - \eta_0 - 9\eta_1 - 9\eta_2 - \eta_3
  \;\le\; 8 + w_2 + 8\Lambda \;\le\; 9(1+\Lambda),
\]
so every decoupled single-parent bound $\Phi_{w,\eta}(4)/(1+\Lambda)$ is at
most~$9$. Equality $\Phi_{w,\eta}(4)=9$ with $\Lambda=0$ is attained at
$w=(1,1,1,1,1)$ and $\eta=(1,\frac{5}{18},\frac{5}{18},1)$.
\end{proposition}

\begin{proof}
Because $J_{t-j}(\det_4)X_j\subseteq N_t$ holds for each of the following five
explicit choices of $(X,N)$, the definition of $\Lambda$ yields five linear
inequalities:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item On $\mathrm{diag}$, taking $X_2=E_2, X_3=E_3, N_3=E_3, N_4=E_4$ (all
  other spaces zero, so all $\rho_j=0$) gives $w_2 - 1 \le \Lambda$.
  \item On $\mathrm{diag}$, taking $X_j=E_j$ ($0\le j\le 3$), $N_1=0$,
  $N_2=E_2, N_3=E_3, N_4=E_4$ ($\rho_0=1$, other $\rho_j=0$) gives
  $w_0+w_1-1-\eta_0\le\Lambda$.
  \item On $B_{2\times 2}$, taking $X_j=E_j$ ($1\le j\le 3$),
  $N_2=\langle z_1z_4-z_2z_3\rangle$ ($\dim N_2=1$), $N_3=E_3, N_4=E_4$
  ($\rho_1=3$, other $\rho_j=0$) gives $w_1+\frac{5}{6}w_2-1-3\eta_1\le\Lambda$.
  \item On $B_{2\times 2}$, taking the dual witness
  $X_2=\langle z_1z_4-z_2z_3\rangle^\perp$ (with respect to the Gorenstein
  pairing $\langle f,g\rangle:=[z_1z_2z_3z_4](fg)$ on $E$, i.e.,
  $X_2=\Span\{z_1z_2,z_1z_3,z_2z_4,z_3z_4,z_1z_4+z_2z_3\}$, $\dim X_2=5$),
  $X_3=E_3$, $N_3=0, N_4=E_4$ ($\rho_2=3$, other $\rho_j=0$) gives
  $\frac{5}{6}w_2+w_3-1-3\eta_2\le\Lambda$.
  \item On $\mathrm{diag}$, taking $X_3=E_3, N_4=0$ (all other spaces zero,
  $\rho_3=1$) gives $w_3-\eta_3\le\Lambda$.
\end{enumerate}
Weighting (ii)--(v) by the positive dual multipliers $(1,3,3,1)$ produces the
exact identity
\begin{align*}
  \Phi_{w,\eta}(4)
  &\;=\; 8 + w_2 - (\eta_0+1-w_0-w_1)
  - 3\!\left(3\eta_1+1-w_1-\tfrac{5}{6}w_2\right)\\
  &\qquad - 3\!\left(3\eta_2+1-\tfrac{5}{6}w_2-w_3\right)
  - (\eta_3-w_3) \;\le\; 8 + w_2 + 8\Lambda \;\le\; 9(1+\Lambda).
\end{align*}

It remains to verify that $w=\mathbf{1}:=(1,1,1,1,1)$ and
$\eta:=(1,\frac{5}{18},\frac{5}{18},1)$ satisfy both $\Phi_{w,\eta}(4)=9$ and
$\Lambda_{w,\eta}(B(\mathrm{diag}))=\Lambda_{w,\eta}(B(B_{2\times 2}))=0$.
Direct substitution gives
$\Phi_{w,\eta}(4)=16-(1+\frac{5}{2}+\frac{5}{2}+1)=9$. Because $\eta\ge 1/\gamma^*$
componentwise, $\Lambda_{\mathbf{1},\eta}(B(\mathrm{diag}))\le\Lambda_{\gamma^*}(B(\mathrm{diag}))=0$
by the proof of Theorem~\ref{thm:dominant}, while $X=N=0$ attains $0$.

For $B_{2\times 2}$ (working over $\KK$ by invariance of dimensions and ranks
under field extension, and abbreviating $\mu_v:=M_{z(v)}$), it suffices to show
that each layer term
$T_j:=\frac{x_j}{C_j}-\frac{n_{j+1}}{C_{j+1}}-\eta_j\rho_j(X_j,N_{j+1})$
($x_j=\dim X_j$, $n_t=\dim N_t$) is nonpositive for all subspaces
$X_j\subseteq E_j$ and $N_{j+1}\subseteq E_{j+1}$. Parametrize
$\mathcal{V}=\{v_1 v_4=v_2 v_3\}$ by
$v=(a_1 b_1,a_1 b_2,a_2 b_1,a_2 b_2)$ and set
$\mathcal{V}^\circ:=\mathcal{V}\cap(\KK^\times)^4$. Because $\mathcal{V}$
contains the four coordinate vectors $e_1,\dots,e_4$, we have $T_0\le 0$
(if $x_0=1$ and $n_1\le 3$, then $\rho_0=1$). Under the Gorenstein pairing
$\langle f,g\rangle=[z_1z_2z_3z_4](fg)$, each $\mu_v:E_j\to E_{j+1}$ is
self-adjoint, so $\rho_{3-j}(X_{3-j},N_{4-j})=\rho_j(N_{4-j}^\perp,X_{3-j}^\perp)$
and hence $T_3(X_3,N_4)=T_0(N_4^\perp,X_3^\perp)\le 0$ and
$T_2(X_2,N_3)=T_1(N_3^\perp,X_2^\perp)$. Thus it suffices to prove
$36\,T_1=9x_1-6n_2-10\rho_1\le 0$.

Assume $9x_1>6n_2$, so $x_1\ge 1$ and $n_2\le 1,2,4,5$ for $x_1=1,2,3,4$
respectively. Row-reducing a basis of $X_1\subseteq E_1$ and multiplying by
$z_1,\dots,z_4$ yields $\dim(E_1\cdot X_1)\ge 3,5,6,6$ for $x_1=1,2,3,4$
respectively, strictly exceeding $n_2$; since $e_1,\dots,e_4\in\mathcal{V}$,
this forces $\rho_1\ge 1$. Consequently $n_2\ge 5$ gives
$9x_1-6n_2-10\rho_1\le 36-30-10<0$, while $n_2=0$ gives $\rho_1=x_1$ (as
$\mu_v:E_1\to E_2$ is injective on $\mathcal{V}^\circ$) and $-x_1\le 0$.

If $1\le n_2\le 3$, injectivity of $\mu_v$ on $\mathcal{V}^\circ$ gives
$\rho_1\ge x_1-n_2$. Whenever $\rho_1\ge x_1-n_2+1$, we obtain
$9x_1-6n_2-10\rho_1\le 4n_2-x_1-10$, which is strictly negative for
$n_2\le 2$ (as $x_1\ge 1$) and for $n_2=3$ (where $9x_1>18$ forces $x_1\ge 3$).
Hence $T_1>0$ would force $\rho_1=x_1-n_2$ (and $x_1\le 3$ when $n_2=1$, since
$(4,1,3)$ gives $T_1=0$), meaning $N_2\subseteq\mu_v(X_1)\subseteq\mu_v(E_1)$
for every $v\in\mathcal{V}^\circ$. Direct multiplication shows that the two
elements
\[
  k_1(a,b) \;:=\; a_1^2 b_1 b_2 z_1 z_2 - a_1 a_2 b_1^2 z_1 z_3
  - a_1 a_2 b_2^2 z_2 z_4 + a_2^2 b_1 b_2 z_3 z_4,
\]
\[
  k_2(a) \;:=\; a_1^2 z_1 z_2 - a_1 a_2(z_1 z_4+z_2 z_3) + a_2^2 z_3 z_4
\]
lie identically in $\ker(\mu_v:E_2\to E_3)=\mu_v(E_1)^\perp$. Pairing any
$w=\sum_{s<t}w_{st}z_s z_t\in\bigcap_{v\in\mathcal{V}^\circ}\mu_v(E_1)$ with
$k_2(a)$ forces $w_{12}=w_{34}=0$ and $w_{23}=-w_{14}$, and pairing with
$k_1(a,b)$ then forces $w_{13}=w_{24}=0$; hence
$\bigcap_{v\in\mathcal{V}^\circ}\mu_v(E_1)\subseteq\langle z_1 z_4-z_2 z_3\rangle$
(with equality by the preimage identity below).
This rules out $n_2\in\{2,3\}$ immediately, and at $n_2=1$ forces
$N_2=\langle z_1 z_4-z_2 z_3\rangle$. On $\mathcal{V}^\circ$, the unique
preimage of $2v_1 v_4(z_1 z_4-z_2 z_3)$ under $\mu_v$ is
$u(v)=v_1 z_1-v_2 z_2-v_3 z_3+v_4 z_4$; since $\{u(v):v\in\mathcal{V}^\circ\}$
spans $E_1$, we get $X_1=E_1$ ($x_1=4$), contradicting $x_1\le 3$.

Finally, if $n_2=4$, then $9x_1-24-10\rho_1>0$ with $\rho_1\ge 1$ leaves only
$(x_1,n_2,\rho_1)=(4,4,1)$. Passing to the $2$-dimensional dual subspace
$Y:=N_2^\perp=\Span\{f,g\}\subseteq E_2$, the condition $\rho_1(E_1,N_2)\le 1$
becomes $\rk(\mu_v:Y\to E_3)\le 1$ for all $v=(a_1 b_1,a_1 b_2,a_2 b_1,a_2 b_2)$.
For $h=\sum_{s<t}c_{st}z_s z_t\in E_2$, write
$M(h)\in\KK[a_1,a_2,b_1,b_2]^4$ for the coordinate vector of $\mu_v(h)$ in the
basis $(z_1 z_2 z_3,z_1 z_2 z_4,z_1 z_3 z_4,z_2 z_3 z_4)$:
\begin{align*}
  M(h) \;=\; \big(&c_{23}a_1 b_1+c_{13}a_1 b_2+c_{12}a_2 b_1,\;
  c_{24}a_1 b_1+c_{14}a_1 b_2+c_{12}a_2 b_2,\\
  &c_{34}a_1 b_1+c_{14}a_2 b_1+c_{13}a_2 b_2,\;
  c_{34}a_1 b_2+c_{24}a_2 b_1+c_{23}a_2 b_2\big).
\end{align*}
Because $h\mapsto M(h)$ is injective and $M(f),M(g)$ are linearly dependent
over $\KK(a,b)$ yet non-proportional over $\KK$, unique factorization in
$\KK[a_1,a_2,b_1,b_2]$ gives $M(f)=p\cdot W$ and $M(g)=q\cdot W$ for a nonzero
bihomogeneous vector $W\in\KK[a_1,a_2,b_1,b_2]^4$ and coprime bihomogeneous
polynomials $p,q$ of common bidegree $(\delta_1,\delta_2)\in\{(1,1),(1,0),(0,1)\}$.
\begin{itemize}
  \item If $(\delta_1,\delta_2)=(1,1)$, then $W\in\KK^4\setminus\{0\}$ is
  constant. Any two vanishing coordinates of $M(h)$ kill five of the six
  coefficients $c_{st}$ (two $3$-subsets of $\{1,2,3,4\}$ contain five distinct
  pairs), which would force $f,g$ into a $1$-dimensional space. Hence $W$ has
  at least three nonzero entries; since each coordinate of $M(h)$ omits a
  distinct monomial among $\{a_2 b_2,a_2 b_1,a_1 b_2,a_1 b_1\}$, both $p$ and
  $q$ must be scalar multiples of the single remaining monomial, contradicting
  $\gcd(p,q)=1$.
  \item If $(\delta_1,\delta_2)=(1,0)$, replacing $(f,g)$ by a basis of $Y$
  gives $p=a_1$ and $q=a_2$. Writing $f=\sum_{s<t}c_{st}z_s z_t$ and
  $g=\sum_{s<t}c'_{st}z_s z_t$, vanishing of all $a_2$-terms in $M(f)=a_1 W(b)$
  forces $c_{12}=c_{13}=c_{14}=c_{23}=c_{24}=0$, so $f=c_{34}z_3 z_4$
  ($c_{34}\neq 0$) and $W(b)=(0,0,c_{34}b_1,c_{34}b_2)$. Matching
  $M(g)=a_2 W(b)$ in the third and fourth coordinates forces
  $c'_{14}=c'_{23}=c_{34}$, whence the $a_1 b_1$ coefficient in the first
  coordinate of $M(g)$ equals $c_{34}\neq 0$, contradicting $M(g)_1=0$.
  \item The case $(\delta_1,\delta_2)=(0,1)$ is identical upon swapping indices
  $2\leftrightarrow 3$ (which exchanges $(a_1,a_2)\leftrightarrow(b_1,b_2)$).
\end{itemize}
Thus $(4,4,1)$ is impossible, $T_1\le 0$ universally, and
$\Lambda_{w,\eta}(B(B_{2\times 2}))=0$.
\end{proof}

\section{The \texorpdfstring{\(4\times 4\)}{4x4} Determinant: Proof of Theorem~\ref{thm:det4}}\label{sec:det4}

Proposition~\ref{prop:lp-barrier} shows why a pure decoupled single-parent
bound stops at $9$: to reach $10$, we must keep the standard $\gamma^*$-weights
($\Phi^*(4)=\frac{19}{2}$), prove that \emph{only} $U_2\otimes V_2$-block
summands can carry positive defect (and each carries at most $\frac{1}{12}$),
and then confront the forced surplus of $U_2\otimes V_2$ summands with a second
invariant evaluated on the \emph{same} decomposition.

For a nonzero product $F_i=\prod_{s=1}^4\ell_{is}$ over $\KK$ with factor
coefficient matrices $M_{i1},\dots,M_{i4}\in\KK^{4\times 4}$, let
$V_i:=\Span_{\KK}\{M_{i1},\dots,M_{i4}\}\subseteq\KK^{4\times 4}$ and define
its \emph{height} $h_i:=\dim_{\KK}V_i\in\{1,2,3,4\}$. Our first lemma
classifies every non-dominant subspace of dimension at most $4$.

\begin{lemma}[Segre classification of non-dominant subspaces in \(\KK^{4\times 4}\)]\label{lem:segre}
Let $V\subseteq\KK^{4\times 4}$ be a subspace of dimension $h$ with $1\le h\le 4$, and
consider the rank-one evaluation map
$\Phi_V:\KK^4\times\KK^4\to V^*$, $(\alpha,\beta)\mapsto(M\mapsto\alpha^T M\beta)$.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item If $h\le 3$, then $\Phi_V$ is dominant.
  \item If $h=4$, then $\Phi_V$ fails to be dominant if and only if there exist
  $2$-dimensional subspaces $U_2,V_2\subseteq\KK^4$ such that
  $V=U_2\otimes V_2$.
  \item Whenever $h\le 3$, the quadratic annihilator $J_2(\det_4)$ maps
  surjectively onto $\Sym^2(V^*)$; consequently, $J_{t-j}(\det_4)X_j=S_{t-j}X_j$
  in $B(F_i)$ for every $h_i\le 3$ summand and all $t\ge j+2$.
\end{enumerate}
\end{lemma}

\begin{proof}
At $(\alpha,\beta)\in(\KK^4\setminus\{0\})^2$, the differential
$d\Phi_V(\alpha,\beta)(\dot\alpha,\dot\beta)(M)=\dot\alpha^T M\beta+\dot\beta^T M^T\alpha$
fails to be surjective if and only if some nonzero $M\in V$ satisfies
$M\beta=0$ and $M^T\alpha=0$. Consider the projective incidence variety
\[
  \mathcal{I}_V
  \;:=\; \big\{([M],[\alpha],[\beta])\in\PP(V)\times\PP^3\times\PP^3
  : M\beta=0,\; M^T\alpha=0\big\}
\]
and its projections $\pi_1:\mathcal{I}_V\to\PP(V)$ and
$\pi_{23}:\mathcal{I}_V\to\PP^3\times\PP^3$. Since
$\operatorname{char}K=0$, $\Phi_V$ fails to be dominant if and only if
$d\Phi_V$ is everywhere rank-deficient, i.e., $\dim\pi_{23}(\mathcal{I}_V)=6$.
Stratify $\PP(V)$ (of dimension $h-1\le 3$) by matrix rank $r=\rk(M)\in\{1,2,3,4\}$.
Over a rank-$r$ point $[M]$, the fiber $\PP(\ker M)\times\PP(\ker M^T)$ has
dimension $2(3-r)=6-2r$:
\begin{itemize}
  \item $r=4$: empty fiber;
  \item $r=3$: fiber dimension $0$, total dimension $\le 3<6$;
  \item $r=2$: fiber dimension $2$, total dimension $\le(h-1)+2\le 5<6$;
  \item $r=1$: fiber dimension $4$. Writing $R_1(V):=\Sigma\cap\PP(V)$ and
  $\mathcal{I}_1:=\pi_1^{-1}(R_1(V))$, where
  $\Sigma=\PP^3\times\PP^3\subset\PP^{15}$ is the Segre variety, achieving
  $\dim\pi_{23}(\mathcal{I}_1)=6$ requires $\dim R_1(V)\ge 2$.
\end{itemize}

If $h\le 2$, then $\dim R_1(V)\le h-1\le 1$, impossible. If $h=3$, then
$\dim R_1(V)=2$ forces $R_1(V)=\PP(V)=\PP^2\subset\Sigma$. Every linear space
of rank-one matrices lies inside a single row space $u_0\otimes\KK^4$ or a
single column space $\KK^4\otimes v_0$, which constrains all $[\alpha]\in\PP(u_0^\perp)$
or $[\beta]\in\PP(v_0^\perp)$ and bounds $\dim\pi_{23}(\mathcal{I}_1)\le 2+3=5<6$.
This proves~(1).

Suppose $h=4$. If $\dim R_1(V)=3$, then $V$ consists entirely of rank-one
matrices and again lies in a single row or column space, giving
$\dim\pi_{23}(\mathcal{I}_1)\le 5<6$. Thus non-dominance requires
$\dim R_1(V)=2$. Let $Z\subseteq R_1(V)$ be a $2$-dimensional irreducible
component inside $\PP(V)\cong\PP^3$ with $\dim\pi_{23}(\pi_1^{-1}(Z))=6$.
Because the homogeneous ideal of $\Sigma$
is generated by $2\times 2$ minors (quadrics) and does not vanish identically on
$\PP(V)$, the irreducible hypersurface $Z\subset\PP^3$ has degree $1$ or $2$:
\begin{itemize}
  \item If $\deg Z=1$, then $Z=\PP^2\subset\Sigma$ lies in a single row or
  column ruling, forcing $\dim\pi_{23}(\pi_1^{-1}(Z))\le 5<6$, a contradiction.
  \item If $\deg Z=2$ and $Z$ is a singular quadric cone with vertex
  $[u_0\otimes v_0]$, every ruling line of $Z$ through the vertex lies in
  $\Sigma$ and hence belongs either to $\{[u_0]\}\times\PP^3$ or to
  $\PP^3\times\{[v_0]\}$. Because $Z\setminus\{[u_0\otimes v_0]\}$ is
  irreducible, all ruling lines belong to the same family, so $Z$ lies in
  $u_0\otimes\KK^4$ or $\KK^4\otimes v_0$, again forcing
  $\dim\pi_{23}(\pi_1^{-1}(Z))\le 5<6$.
  \item If $\deg Z=2$ and $Z\cong\PP^1\times\PP^1$ is a smooth quadric, its
  embedding into $\PP^3\times\PP^3$ is given by two basepoint-free line bundles
  whose bidegrees in $\operatorname{Pic}(\PP^1\times\PP^1)=\ZZ^2$ are
  nonnegative and sum to $(1,1)$. Neither projection can be constant (else $Z$
  lies in a single row or column), so the bidegrees are $(1,0)$ and $(0,1)$.
  Non-constancy of degree-$1$ maps $\PP^1\to\PP^3$ forces their images to be
  projective lines $\PP(U_2)$ and $\PP(V_2)$, and
  $V=\Span(Z)=U_2\otimes V_2$.
\end{itemize}
Conversely, if $V=U_2\otimes V_2$, then $\Phi_V$ factors through the
$2\times 2$ determinant quadric cone in $V^*$ and has $3$-dimensional image,
proving~(2).

For~(3), recall the $\GL_4\times\GL_4$-decomposition
$\Sym^2(\KK^4\otimes\KK^4)=(\Sym^2\KK^4\otimes\Sym^2\KK^4)\oplus(\Lambda^2\KK^4\otimes\Lambda^2\KK^4)$,
where the second summand is spanned by the $2\times 2$ minors and equals
$\partial^2\det_4$. Under duality, $J_2(\det_4)=\Ann_S(\det_4)_2$ is the
orthogonal complement of $\Lambda^2\KK^4\otimes\Lambda^2\KK^4$. If a nonzero
$Q\in\Sym^2(V)$ lay in $\Lambda^2\KK^4\otimes\Lambda^2\KK^4$, then $Q$ would
vanish identically on all rank-one matrices, so $\im(\Phi_V)$ would be
contained in the quadric $\{Q=0\}\subset V^*$, contradicting~(1). Hence
$\Sym^2(V)\cap(\Lambda^2\KK^4\otimes\Lambda^2\KK^4)=0$, and dualizing gives the
surjection $J_2(\det_4)\twoheadrightarrow\Sym^2(V^*)$. Since $S$ acts on
$B(F_i)$ through $\Sym(V_i^*)$ and $J_{t-j}(\det_4)\supseteq S_{t-j-2}J_2(\det_4)$,
we get $J_{t-j}(\det_4)X_j=S_{t-j}X_j$ for all $t\ge j+2$.
\end{proof}

Next, we prove that every summand of height $h_i\le 3$ has zero
$\gamma^*$-defect. Here it is crucial to work with the true apolar module
$B_i$ (and not replace it by an ambient Boolean algebra) and to take common
image intersections strictly over dense open evaluation sets.

\begin{lemma}[Zero \(\gamma^*\)-defect for all low-height summands]\label{lem:low-height}
Let $F_i=\prod_{s=1}^4\ell_{is}$ be any nonzero degree-$4$ product over $\KK$
with height $h_i\le 3$. Then $\Lambda_{\gamma^*}(B_i)=0$.
\end{lemma}

\begin{proof}
Write $x_j:=\dim_{\KK}X_j$, $n_t:=\dim_{\KK}N_t$, $b_j:=\dim_{\KK}B_{i,j}$, and
\[
  T_j \;:=\; \frac{x_j}{C_j} - \frac{n_{j+1}}{C_{j+1}} - \frac{\rho_j(X_j,N_{j+1})}{\gamma_j^*}
  \qquad (0\le j\le 3,\quad \gamma^*=(1,4,4,1)).
\]
By Lemma~\ref{lem:segre}(1) and~(3), the rank-one operators $L_{\alpha,\beta}|_{B_i}$
are Zariski-dense in $V_i^*$, and $J_{t-j}(\det_4)X_j=S_{t-j}X_j$ for all
$t\ge j+2$. Note that $B_i$ is a graded Gorenstein algebra with $1$-dimensional
socle $B_{i,4}=\KK$, so $b_0=b_4=1$ and every nonzero element
of $B_{i,j}$ multiplies with $S_{4-j}$ onto $B_{i,4}$. Moreover, in
characteristic zero the logarithmic derivative
$L(F_i)/F_i=\sum_{s=1}^4 L(\ell_{is})/\ell_{is}$ shows that
$\Ann_S(F_i)_1=V_i^\perp$, whence $b_1=b_3=h_i$.

\emph{Boundary cases.} If $X_0=X_1=X_2=0$, then $\sum_{j=0}^3 T_j\le T_3=\frac{x_3}{4}-n_4-\rho_3$.
If $n_4=1$ then $T_3\le\frac{3}{4}-1<0$; if $n_4=0$ and $x_3=0$ then $T_3=0$;
if $n_4=0$ and $x_3\ge 1$ then
Gorenstein duality gives $\rho_3=1$, again forcing $T_3\le\frac{3}{4}-1<0$.
Suppose henceforth that $X_0,X_1,X_2$ are not all zero. Then $S_{4-j}X_j=B_{i,4}$
forces $n_4=1$, so $T_3\le\frac{h_i}{4}-1$.

If $x_0=1$, then $S_2 X_0=B_{i,2}$, $S_3 X_0=B_{i,3}$, and $S_4 X_0=B_{i,4}$
force $n_2=b_2$, $n_3=h_i$, and $n_4=1$. If $n_1<h_i$, then density of
$L_{\alpha,\beta}$ in $V_i^*$ gives $\rho_0=1$, so $T_0\le 1-\frac{n_1}{4}-1\le 0$
and $\sum T_j\le 0+(\frac{h_i}{4}-\frac{b_2}{6})+(\frac{b_2}{6}-\frac{h_i}{4})+(\frac{h_i}{4}-1)=\frac{h_i}{4}-1<0$.
If $n_1=h_i$, then $T_0=1-\frac{h_i}{4}$, and telescoping gives
$\sum T_j\le (1-\frac{h_i}{4})+(\frac{h_i}{4}-\frac{b_2}{6})+(\frac{b_2}{6}-\frac{h_i}{4})+(\frac{h_i}{4}-1)=0$.

Thus we may assume $x_0=0$ (so $T_0\le 0$) and $n_4=1$ (so $T_3\le\frac{h_i}{4}-1$).
We analyze $h_i=1,2,3$ in turn.

\emph{Case $h_i=1$ ($F_i\sim y_1^4$, $b=(1,1,1,1,1)$).}
We have $T_1\le\frac{1}{4}$, $T_2\le\frac{1}{6}$, and $T_3\le-\frac{3}{4}$, so
$\sum T_j\le\frac{1}{4}+\frac{1}{6}-\frac{3}{4}=-\frac{1}{3}<0$.

\emph{Case $h_i=2$ ($b=(1,2,b_2,2,1)$ with $b_2\in\{2,3\}$).}
Indeed, if $b_2=1$, then $\partial^2 F_i=\Span_{\KK}\{q\}$ for a nonzero
binary quadric $q$, so $\partial_a\partial_b F_i=c_{ab}q$ for a symmetric
$2\times 2$ matrix $(c_{ab})$. After a linear change of coordinates on
$\Span\{y_1,y_2\}$ diagonalizing $(c_{ab})$, having $\rk(c_{ab})=2$ would give
$\partial_1\partial_2 F_i=0$ with $\partial_1^2 F_i,\partial_2^2 F_i$ nonzero
multiples of $q$, forcing $\partial_2 q=\partial_1 q=0$, impossible for a
nonzero quadric in characteristic zero. Hence $\rk(c_{ab})=1$, so after a
linear change $\partial_2\partial_a F_i=0$ ($a=1,2$) and $F_i=c y_1^4$,
contradicting $h_i=2$.
In two variables $y_1,y_2$, we claim that a generic $L\in V_i^*$ is injective
on $B_{i,1}\to B_{i,2}$ (rank $2$) and surjective on $B_{i,2}\to B_{i,3}$
(rank $2$, kernel dimension $b_2-2\le 1$). Indeed, if $b_2=3$ then
$\Ann(F_i)_2=0$, so $L\cdot D\in\Ann(F_i)_2$ implies $D=0$ for every nonzero
$L\in V_i^*$; if $b_2=2$ then $\Ann(F_i)_2$ is $1$-dimensional, generated by a
single nonzero binary quadric $Q$, and choosing any $L\in V_i^*$ not dividing
$Q$ again ensures $L\cdot D\in\langle Q\rangle\implies D=0$. By Gorenstein
duality, the transpose $L:B_{i,2}\to B_{i,3}$ is surjective of rank $2$ with
kernel dimension $b_2-2\le 1$.

Consequently, $\rho_1\ge\max(0,x_1-n_2)$ and $\rho_2\ge\max(0,x_2-(b_2-2)-n_3)\ge\max(0,x_2-1-n_3)$.
Checking $n_2\in\{0,1,2,3\}$ with $x_1\le 2$ gives
$T_1=\frac{x_1-\rho_1}{4}-\frac{n_2}{6}\le\frac{\min(x_1,n_2)}{4}-\frac{n_2}{6}\le\frac{1}{6}$
(attained at $x_1=n_2=2$); similarly $n_3\in\{0,1,2\}$ with $x_2\le 3$ gives
$T_2=\frac{x_2}{6}-\frac{n_3+\rho_2}{4}\le\frac{x_2}{6}-\frac{\max(n_3,x_2-1)}{4}\le\frac{1}{6}$
(this algebraic relaxation reaches $\frac{1}{6}$ at $x_2=1, n_3=0$, where
Gorenstein nondegeneracy in fact forces $\rho_2=1$ and $T_2=-\frac{1}{12}$, so
the bound $T_2\le\frac{1}{6}$ holds strictly). Together with
$T_3\le\frac{2}{4}-1=-\frac{1}{2}$,
we get $\sum T_j\le 0+\frac{1}{6}+\frac{1}{6}-\frac{1}{2}=-\frac{1}{6}<0$.

\emph{Case $h_i=3$.}
Up to $\GL_3(\KK)$-change of coordinates on $V_i$, choosing three independent
factors $y_1,y_2,y_3$ and counting the number of nonzero coefficients in the
fourth factor $c_1 y_1+c_2 y_2+c_3 y_3$ leaves exactly three orbits:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{$F_i=y_1^2 y_2 y_3$ or $F_i=y_1 y_2(y_1+y_2)y_3$ ($b=(1,3,4,3,1)$).}
  We check directly that $L=\partial_1+\partial_2+\partial_3$ has rank $3$ on
  $B_{i,1}\to B_{i,2}$ in both orbits. For $y_1^2 y_2 y_3$, in the bases
  $(y_1 y_2 y_3, y_1^2 y_3, y_1^2 y_2)$ of $B_{i,1}$ and
  $(y_2 y_3, y_1 y_3, y_1 y_2, y_1^2)$ of $B_{i,2}$, the matrix of $L$ is
  \[
    \begin{pmatrix} 1&0&0\\ 1&2&0\\ 1&0&2\\ 0&1&1 \end{pmatrix},
  \]
  whose top $3\times 3$ minor equals $4\neq 0$. For $y_1 y_2(y_1+y_2)y_3$, in
  the bases $(\partial_1 F_i, \partial_2 F_i, \partial_3 F_i)$ of $B_{i,1}$ and
  $(y_2 y_3, y_1 y_3, 2y_1 y_2+y_2^2, y_1^2+2y_1 y_2)$ of $B_{i,2}$, the matrix
  of $L$ is
  \[
    \begin{pmatrix} 4&2&0\\ 2&4&0\\ 1&0&1\\ 0&1&1 \end{pmatrix},
  \]
  whose top $3\times 3$ minor equals $12\neq 0$. By Gorenstein duality, $L$ also
  has rank $3$ on $B_{i,2}\to B_{i,3}$ (kernel dimension $1$).

  Hence $\rho_1\ge\max(0,x_1-n_2)$, with the extra observation that if $x_1=3$
  and $n_2=3$ then $S_1 B_{i,1}=B_{i,2}\not\subseteq N_2$ forces $\rho_1\ge 1$.
  Checking $n_2\in\{0,1,2,3,4\}$ gives $T_1\le\max(0,\frac{1}{12},\frac{1}{6},0,\frac{1}{12})=\frac{1}{6}$.
  For $T_2$, we have $\rho_2\ge\max(0,x_2-1-n_3)$, and if $x_2=1, n_3=0$ then
  Gorenstein nondegeneracy forces $\rho_2=1$ (so $T_2=-\frac{1}{12}$); checking
  $n_3\in\{0,1,2,3\}$ with $x_2\le 4$ gives $T_2\le\frac{1}{12}$. Since
  $T_3\le\frac{3}{4}-1=-\frac{1}{4}$, we obtain
  $\sum T_j\le 0+\frac{1}{6}+\frac{1}{12}-\frac{1}{4}=0$.

  \item \emph{$F_i=y_1 y_2 y_3(y_1+y_2+y_3)$ ($b=(1,3,6,3,1)$).}
  In the Leibniz lift $E=\KK[z_1,z_2,z_3,z_4]/(z_s^2)$, we have
  $B_{i,1}\cong S'_1:=\Span\{u_1,u_2,u_3\}$ with $u_a:=z_a+z_4$ ($a=1,2,3$),
  and $u_a^2=2z_a z_4$, $u_a u_b=z_a z_b+z_a z_4+z_b z_4$ span all of $E_2$;
  moreover, the six complementary products $\Psi(z_a z_b)$ (namely
  $y_2 y_3, y_1 y_3, y_1 y_2$ and $y_a(y_1+y_2+y_3)$ for $a=1,2,3$) span
  $\KK[y_1,y_2,y_3]_2$, so $\Psi|_{E_2}:E_2\xrightarrow{\sim}B_{i,2}$ is an
  isomorphism ($b_2=6$). Here
  $L=v_1\partial_1+v_2\partial_2+v_3\partial_3$ acts as multiplication
  $\mu_v$ by $\sum_{s=1}^4 v_s z_s$ on the hyperplane
  $H:=\{v\in\KK^4:v_4=v_1+v_2+v_3\}$. Let $H^\circ:=H\cap(\KK^\times)^4$, which
  is Zariski-dense in $H$. For any $v\in(\KK^\times)^4$, rescaling
  $\tilde{z}_s=v_s z_s$ shows that $\mu_v:E_1\to E_2$ is injective and that
  $w=\sum_{1\le a<b\le 4} w_{ab} z_a z_b\in\im(\mu_v:E_1\to E_2)$ if and only if
  \begin{align}
    P_1(v) &:=\; w_{12}v_3 v_4 + w_{34}v_1 v_2 - w_{13}v_2 v_4 - w_{24}v_1 v_3 \;=\; 0, \label{eq:P1}\\
    P_2(v) &:=\; w_{12}v_3 v_4 + w_{34}v_1 v_2 - w_{14}v_2 v_3 - w_{23}v_1 v_4 \;=\; 0. \label{eq:P2}
  \end{align}
  (Indeed, $\im(\mu_{\mathbf{1}})\subset E_2$ is the $4$-dimensional kernel of
  the two alternating functionals $w_{12}+w_{34}-w_{13}-w_{24}$ and
  $w_{12}+w_{34}-w_{14}-w_{23}$; undoing the rescaling $\tilde{z}_s=v_s z_s$
  and clearing $v_1 v_2 v_3 v_4\neq 0$ produces~\eqref{eq:P1}--\eqref{eq:P2}.)

  We claim that $\Igen(H^\circ):=\bigcap_{v\in H^\circ}\im(\mu_v:E_1\to E_2)=0$.
  Indeed, if $P_1$ and $P_2$ vanish identically on the dense open set $H^\circ$,
  then they vanish identically as polynomials in $(v_1,v_2,v_3)$ upon
  substituting $v_4=v_1+v_2+v_3$. In $P_1(v_1,v_2,v_3,v_1+v_2+v_3)$, the
  coefficients of $v_3^2$ and $v_2^2$ are $w_{12}$ and $-w_{13}$, forcing
  $w_{12}=w_{13}=0$; the remaining terms $w_{34}v_1 v_2 - w_{24}v_1 v_3$ then
  force $w_{34}=w_{24}=0$. Substituting these into $P_2$ leaves
  $-w_{14}v_2 v_3 - w_{23}v_1(v_1+v_2+v_3)\equiv 0$, forcing $w_{23}=w_{14}=0$.

  Now let $X_1\subseteq S'_1$ ($x_1\le 3$) and $N_2\subseteq E_2$ ($n_2\le 5$,
  since $n_2=6$ immediately gives $T_1\le\frac{3}{4}-1<0$), and set
  $k:=x_1-\rho_1\in\{0,1,2,3\}$. Because $\rho_1$ is the generic maximum rank on
  $H^\circ$ and $\mu_v$ is injective on $E_1$ for every $v\in H^\circ$, we have
  $\dim(\mu_v(X_1)\cap N_2)\ge k$ for all $v\in H^\circ$. Hence $k\le n_2$, and
  if $k=n_2$ then $N_2\subseteq\mu_v(X_1)\subseteq\im\mu_v$ for all
  $v\in H^\circ$, so $N_2\subseteq\Igen(H^\circ)=0$. Checking all integer pairs
  with $12 T_1 = 3k - 2n_2 \ge 1$:
  \begin{itemize}
    \item $k=n_2\in\{1,2,3\}$ contradicts $N_2\subseteq\Igen(H^\circ)=0$;
    \item the only remaining solution is $(k,n_2)=(3,4)$, which forces $x_1=3$
    (so $X_1=S'_1$) and $\rho_1=0$, hence $S'_1\cdot S'_1\subseteq N_2$. As
    verified above, $S'_1\cdot S'_1=E_2$ has dimension $6>4=n_2$,
    contradiction.
  \end{itemize}
  Thus $T_1(X_1,N_2)\le 0$ for every pair $(X_1,N_2)$. By Gorenstein duality of
  $B_i$, mapping $(X_2,N_3)$ to $X'_1:=N_3^\perp\subseteq B_{i,1}$
  ($\dim X'_1=3-n_3$) and $N'_2:=X_2^\perp\subseteq B_{i,2}$
  ($\dim N'_2=6-x_2$) preserves the generic rank $\rho_2(X_2,N_3)=\rho_1(X'_1,N'_2)$
  and satisfies the exact identity
  \[
    T_2(X_2,N_3)
    \;=\; \frac{6-n'_2}{6} - \frac{3-x'_1}{4} - \frac{\rho_1(X'_1,N'_2)}{4}
    \;=\; \frac{1}{4} + T_1(X'_1,N'_2) \;\le\; \frac{1}{4}.
  \]
  Combining $T_0\le 0$, $T_1\le 0$, $T_2\le\frac{1}{4}$, and
  $T_3\le\frac{3}{4}-1=-\frac{1}{4}$ yields $\sum_{j=0}^3 T_j\le 0$. \qedhere
\end{enumerate}
\end{proof}

We now handle the sole remaining non-dominant family $h_i=4$, $V_i=U_2\otimes V_2$,
establishing a uniform upper bound $\frac{1}{12}$ valid for \emph{every} basis
of $U_2\otimes V_2$ (including non-real isotropic bases over $\QQ(i)$ or $\CC$).

\begin{lemma}[Universal \(\frac{1}{12}\) defect ceiling on \(U_2\otimes V_2\)]\label{lem:u2v2-cap}
Let $F_i=\prod_{s=1}^4\ell_{is}$ over $\KK$ have height $h_i=4$ with
$V_i=U_2\otimes V_2$ ($\dim U_2=\dim V_2=2$). Then
\[
  \Lambda_{\gamma^*}(B_i) \;\le\; \frac{1}{12}.
\]
\end{lemma}

\begin{proof}
Since $h_i=4$, the four factors are linearly independent and
$B_i\cong E:=\KK[z_1,z_2,z_3,z_4]/(z_s^2)$. Under the chosen slot basis of
$V_i=U_2\otimes V_2$, the evaluation cone $\mathcal{V}_i=\overline{\im(\Phi_i)}\subset\KK^4$
is the zero locus $\{Q(v)=0\}$ of an irreducible rank-$4$ quadratic form $Q(v)$
(the $2\times 2$ determinant expressed in the slot coordinates; note that $Q$
may contain squared terms $v_s^2$ in an arbitrary basis). Because $\mathcal{V}_i$
is irreducible and not contained in any coordinate hyperplane (each factor
$\ell_{is}\neq 0$ defines a nonzero linear functional on $U_2^*\otimes V_2^*$
and hence does not vanish identically on rank-one functionals $\alpha\otimes\beta$),
the open locus $\mathcal{V}^\circ:=\mathcal{V}_i\cap(\KK^\times)^4$
is Zariski-dense in $\mathcal{V}_i$, and $\Span_{\KK}(\mathcal{V}^\circ)=\KK^4$.

\emph{Boundary layers.} Since $\mathcal{V}^\circ$ spans $\KK^4$, for any proper
subspace $N_1\subsetneq E_1$ we have $\rho_0(E_0,N_1)=1$, giving $T_0\le 0$
(while $N_1=E_1$ gives $T_0\le 1-1=0$). By exact self-duality of $E$, $T_3\le 0$.

\emph{Generic common image intersection.} Set
$\Igen:=\bigcap_{v\in\mathcal{V}^\circ}\im(\mu_v:E_1\to E_2)$. (Restricting to
$\mathcal{V}^\circ$ is vital: at $v=0$ or coordinate points such as $e_1$, the
image collapses.) By~\eqref{eq:P1}--\eqref{eq:P2}, a vector $w\in E_2$ lies in
$\Igen$ if and only if $P_1(v)$ and $P_2(v)$ vanish on $\mathcal{V}^\circ$, and
hence on the irreducible quadric $\{Q=0\}$; by Hilbert's Nullstellensatz, this
holds if and only if $P_1=\lambda_1 Q$ and $P_2=\lambda_2 Q$ for some
$\lambda_1,\lambda_2\in\KK$. Notice that $P_1$, $P_2$, and $P_1-P_2$ are
multilinear (omitting all four squares $v_1^2,v_2^2,v_3^2,v_4^2$) and also
omit disjoint cross-term pairs:
\begin{itemize}
  \item $P_1$ omits $v_1 v_4, v_2 v_3$;
  \item $P_2$ omits $v_1 v_3, v_2 v_4$;
  \item $P_1-P_2 = w_{14}v_2 v_3 + w_{23}v_1 v_4 - w_{13}v_2 v_4 - w_{24}v_1 v_3$
  omits $v_1 v_2, v_3 v_4$.
\end{itemize}
In particular, if $Q$ contains any squared term $v_s^2$, then $P_1=\lambda_1 Q$
and $P_2=\lambda_2 Q$ force $\lambda_1=\lambda_2=0$ immediately. In general,
if $\lambda_1=\lambda_2=0$, then $P_1=P_2=0$ forces $w=0$. If $\lambda_1\neq 0$
and $\lambda_2=0$, then $Q$ must be supported solely on $\{v_1 v_3,v_2 v_4\}$
(since $P_1$ is multilinear and omits $v_1 v_4,v_2 v_3$, while $P_2=0$ forces
$w_{12}=w_{34}=w_{14}=w_{23}=0$), which uniquely determines $w$ up to the
scalar $\lambda_1$. Symmetrically, $\lambda_1=0,\lambda_2\neq 0$ forces $Q$ to
be supported solely on $\{v_1 v_4,v_2 v_3\}$ and determines $w$ up to $\lambda_2$.
Finally, if $\lambda_1\neq 0$ and $\lambda_2\neq 0$, then $Q$ is multilinear
and omits both
$\{v_1 v_4,v_2 v_3\}$ and $\{v_1 v_3,v_2 v_4\}$, so $Q$ is supported solely on
$\{v_1 v_2,v_3 v_4\}$; then $P_1-P_2=(\lambda_1-\lambda_2)Q$ forces
$\lambda_1=\lambda_2$ (since $P_1-P_2$ omits $v_1 v_2,v_3 v_4$), again
determining $w$ up to a single scalar. In every case,
\begin{equation}\label{eq:igen-dim}
  \dim_{\KK}\Igen \;\le\; 1.
\end{equation}

\emph{Inner layers $T_1,T_2\le\frac{1}{12}$.} Let $X_1\subseteq E_1$ and
$N_2\subseteq E_2$ ($n_2\le 5$, as $n_2=6$ gives $T_1\le 0$), and put
$k:=x_1-\rho_1\in\{0,1,2,3,4\}$. Since $\mu_v$ is injective on $E_1$ for every
$v\in\mathcal{V}^\circ$, we have $\dim(\mu_v(X_1)\cap N_2)\ge k$ for all
$v\in\mathcal{V}^\circ$, hence $k\le n_2$, and $k=n_2\implies N_2\subseteq\Igen$.
If $12 T_1 = 3k - 2n_2 \ge 2$, the only integer solutions with
$0\le k\le\min(4,n_2)$ and $n_2\le 5$ are:
\begin{itemize}
  \item $k=n_2\in\{2,3,4\}$, forcing $N_2\subseteq\Igen$ and contradicting~\eqref{eq:igen-dim};
  \item $(k,n_2)=(4,5)$, forcing $x_1=4$ and $\rho_1=0$, so
  $\sum_{v\in\mathcal{V}^\circ}\im(\mu_v)\subseteq N_2\subsetneq E_2$,
  contradicting $\Span_{\KK}(\mathcal{V}^\circ)=\KK^4$ (which gives
  $\sum_{v\in\mathcal{V}^\circ}\im(\mu_v)=E_1\cdot E_1=E_2$).
\end{itemize}
Thus $T_1\le\frac{1}{12}$. By exact self-duality of $E$, $T_2\le\frac{1}{12}$.

\emph{Mutual exclusion of $T_1=\frac{1}{12}$ and $T_2=\frac{1}{12}$.}
Suppose $12 T_1 = 3k - 2n_2 = 1$; the only integer solutions are
$(k,n_2)=(1,1)$ and $(k,n_2)=(3,4)$.
\begin{itemize}
  \item If $(k,n_2)=(1,1)$, then $N_2=\Igen$ is $1$-dimensional, so after
  permuting $\{1,2,3,4\}$ we have $Q(v)=c_1 v_1 v_4 - c_2 v_2 v_3$
  ($c_1,c_2\in\KK^\times$) and $N_2=\langle c_2 z_1 z_4 - c_1 z_2 z_3\rangle$.
  For every $v\in\mathcal{V}^\circ$, the unique preimage $u(v)\in E_1$ of
  $c_2 z_1 z_4 - c_1 z_2 z_3$ under the injective map $\mu_v$ is proportional to
  $v_1 z_1 - v_2 z_2 - v_3 z_3 + v_4 z_4$, since $c_1 v_1 v_4 = c_2 v_2 v_3$ yields
  \[
    \mu_v(v_1 z_1 - v_2 z_2 - v_3 z_3 + v_4 z_4)
    \;=\; 2 v_1 v_4 z_1 z_4 - 2 v_2 v_3 z_2 z_3
    \;=\; \frac{2 v_2 v_3}{c_1}\,(c_2 z_1 z_4 - c_1 z_2 z_3).
  \]
  Since $N_2\subseteq\mu_v(X_1)$ for all $v\in\mathcal{V}^\circ$, we have
  $u(v)\in X_1$ for all $v\in\mathcal{V}^\circ$. Because $\mathcal{V}^\circ$
  linearly spans $\KK^4$ and $(z_1,z_2,z_3,z_4)\mapsto(z_1,-z_2,-z_3,z_4)$ is
  invertible, the vectors $\{u(v):v\in\mathcal{V}^\circ\}$ linearly span all of
  $E_1$, forcing $X_1=E_1$.
  \item If $(k,n_2)=(3,4)$ and $x_1<4$, then $x_1=3$ and $\rho_1=0$, so
  $E_1\cdot X_1=\sum_{v\in\mathcal{V}^\circ}\mu_v(X_1)\subseteq N_2$. Because
  $\dim X_1=3<4$, some coordinate generator $z_s$ lies outside $X_1$; its image
  spans $(E/(X_1))_1$ and satisfies $z_s^2=0$, whence $(E/(X_1))_2=0$ and
  $\dim(E_1\cdot X_1)=6>4=n_2$, contradiction. Hence $X_1=E_1$.
\end{itemize}
Thus $T_1=\frac{1}{12}\implies X_1=E_1$. By exact self-duality of $E$,
$T_2=\frac{1}{12}\implies N_3=0$. However, any feasible pair $(X,N)$ in
$\Lambda_{\gamma^*}(B_i)$ must satisfy $J_2(\det_4)X_1\subseteq N_3$.
Restricting $J_2(\det_4)=(\Lambda^2\KK^4\otimes\Lambda^2\KK^4)^\perp$ to
$V_i=U_2\otimes V_2$ yields the $9$-dimensional hyperplane of $\Sym^2(V_i^*)$
annihilating the $1$-dimensional minor space $\Lambda^2 U_2\otimes\Lambda^2 V_2$.
The quotient map $\Sym^2(V_i^*)\twoheadrightarrow E_2$ has $4$-dimensional
kernel $\Span\{z_1^2,z_2^2,z_3^2,z_4^2\}$, so
$\dim_{\KK}\im(J_2(\det_4)\to E_2)\ge 9-4=5>0$. Choosing any nonzero element
$g=\sum_{a<b}g_{ab}z_a z_b$ in this image (say $g_{12}\neq 0$), the product
$g\cdot z_3$ has nonzero coefficient $g_{12}$ on $z_1 z_2 z_3$, so
$J_2(\det_4)\cdot E_1\neq 0$, contradicting $N_3=0$.

Since $T_0,T_3\le 0$, $T_1,T_2\in\frac{1}{12}\ZZ$ with $T_1,T_2\le\frac{1}{12}$,
and $T_1=T_2=\frac{1}{12}$ is impossible, we conclude that
$\sum_{j=0}^3 T_j\le\frac{1}{12}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:det4}]
The upper bound $\chow_K(\det_4)\le R_K(\det_4)\le 12$ holds over every field
of characteristic $\neq 2$ by the explicit $12$-term decomposition of
Kim--Ju--Kim~\cite[Theorem~4.1]{KimJuKim} (see
also~\cite{JuKimKim}). For the lower bound, passing to $\KK$ does not increase
Chow rank. Assume for contradiction that $\det_4=\sum_{i=1}^m F_i$ over $\KK$
with $m\le 9$ nonzero products $F_i=\prod_{s=1}^4\ell_{is}$.

Let $m_{22}$ be the number of summands $F_i$ with $h_i=4$ and
$V_i=U_i\otimes V'_i$ ($\dim U_i=\dim V'_i=2$). By Lemma~\ref{lem:segre},
the proof of Theorem~\ref{thm:dominant}, and Lemma~\ref{lem:low-height}, every other summand
has $\Lambda_{\gamma^*}(B_i)=0$; by Lemma~\ref{lem:u2v2-cap}, each of the
$m_{22}$ block summands has $\Lambda_{\gamma^*}(B_i)\le\frac{1}{12}$. Applying
Lemma~\ref{lem:filtration} with $\gamma^*=(1,4,4,1)$ (for which
$\Phi^*(4)=16-(1+\frac{9}{4}+\frac{9}{4}+1)=\frac{19}{2}$) gives
\begin{equation}\label{eq:m22-lb}
  \frac{1}{2} \;\le\; \frac{19}{2} - m \;\le\; \sum_{i=1}^m \Lambda_{\gamma^*}(B_i)
  \;\le\; \frac{m_{22}}{12}
  \;\Longrightarrow\; m_{22} \;\ge\; 6.
\end{equation}

On the other hand, apply second-order differentiation to the \emph{same}
decomposition $\det_4=\sum_{i=1}^m F_i$ to get
$\partial^2\det_4\subseteq\sum_{i=1}^m\partial^2 F_i$, and compose with the
canonical $\GL_4\times\GL_4$-equivariant projection
\[
  \pi_\Lambda : \Sym^2(\KK^4\otimes\KK^4) \twoheadrightarrow \Lambda^2\KK^4\otimes\Lambda^2\KK^4.
\]
The target space $\partial^2\det_4=\Lambda^2\KK^4\otimes\Lambda^2\KK^4$ has
dimension $\binom{4}{2}^2=36$ and is fixed by $\pi_\Lambda$. For every summand
$F_i$ (even with repeated or dependent factors), the product rule gives
$\dim_{\KK}\pi_\Lambda(\partial^2 F_i)\le\dim_{\KK}\partial^2 F_i\le\binom{4}{2}=6$.
For each of the $m_{22}$ summands with $V_i=U_i\otimes V'_i$, we have
$\partial^2 F_i\subseteq\Sym^2(U_i\otimes V'_i)$, and hence
\[
  \pi_\Lambda(\partial^2 F_i) \;\subseteq\; \Lambda^2 U_i \otimes \Lambda^2 V'_i,
\]
which has dimension $1$. Therefore
\[
  36 \;=\; \dim_{\KK}\partial^2\det_4
  \;\le\; \sum_{i=1}^m \dim_{\KK}\pi_\Lambda(\partial^2 F_i)
  \;\le\; 1\cdot m_{22} + 6\cdot(m-m_{22})
  \;\le\; 54 - 5m_{22},
\]
forcing $m_{22}\le\lfloor 18/5\rfloor = 3$, in direct contradiction
with~\eqref{eq:m22-lb}. Hence $\chow_K(\det_4)\ge 10$.
\end{proof}

\section{Why the Permanent Escapes: Dual Biaxial Clifford Telescope}\label{sec:clifford}

Theorem~\ref{thm:alln-det} separates $\det_n$ sharply from $\perm_n$ for all
$n\ge 3$. To understand algebraically why $\perm_n$ avoids the same lower
bound---and what the dual telescope still forces on every length-$\le 2^{n-1}$
decomposition of $\perm_n$---we pass to the biaxial Clifford lift of
$L_{\alpha,\beta}$.

Extending scalars to $K':=K(\sqrt{-1})$ does not change dimensions or ranks.
Put $k:=\lfloor n/2\rfloor$, $b_0:=2^k$, and $b:=b_0^2=4^k$. Using standard
Pauli tensor products over $K'$ on $((K')^2)^{\otimes k}\cong(K')^{b_0}$, construct
$2k$ anticommuting involutions $\gamma_1,\dots,\gamma_{2k}\in\GL_{b_0}(K')$
($\gamma_r^2=I_{b_0}$, $\gamma_r\gamma_{r'}=-\gamma_{r'}\gamma_r$ for
$r\neq r'$), and when $n=2k+1$ is odd adjoin the chirality matrix
$\gamma_{2k+1}:=i^k\gamma_1\cdots\gamma_{2k}$ (which satisfies
$\gamma_{2k+1}^2=I_{b_0}$ and anticommutes with $\gamma_1,\dots,\gamma_{2k}$).
On $(K')^b:=(K')^{b_0}\otimes_{K'}(K')^{b_0}$, define two mutually commuting
families $\Gamma_r:=\gamma_r\otimes I_{b_0}$ and
$\Delta_c:=I_{b_0}\otimes\gamma_c$ in $\GL_b(K')$ ($1\le r,c\le n$), so that
\[
  \Gamma_r^2=\Delta_c^2=I_b,\qquad
  \Gamma_r\Gamma_{r'}=-\Gamma_{r'}\Gamma_r\;(r\neq r'),\qquad
  \Delta_c\Delta_{c'}=-\Delta_{c'}\Delta_c\;(c\neq c'),\qquad
  \Gamma_r\Delta_c=\Delta_c\Gamma_r.
\]
Over the rational function field $\mathbb{K}:=K'(\alpha_1,\dots,\alpha_n,\beta_1,\dots,\beta_n)$,
define the \emph{biaxial Clifford differential operator}
\[
  D_{\alpha,\beta}
  \;:=\; \sum_{r=1}^n\sum_{c=1}^n \alpha_r\beta_c\,(\Gamma_r\Delta_c)\otimes\partial_{rc}
  \;\in\; \End_{\mathbb{K}}(\mathbb{K}^b)\otimes_{K'} S_1.
\]
On the permanent's apolar algebra $A(\perm_n)\otimes_{K'}\mathbb{K}^b$, the
linear isomorphism
$\Psi_{\mathrm{Cl}}:(\Lambda^j\mathbb{K}^n\otimes\Lambda^j\mathbb{K}^n)\otimes\mathbb{K}^b\xrightarrow{\sim}A_j(\perm_n)\otimes\mathbb{K}^b$
sending $(e_I\otimes e_J)\otimes w\mapsto\perm(X_{I^c,J^c})\otimes(\Gamma_I\Delta_J w)$
(where $\Gamma_I=\Gamma_{i_1}\cdots\Gamma_{i_j}$ in increasing index order)
conjugates $((\alpha\wedge\cdot)\otimes(\beta\wedge\cdot))\otimes I_b$ exactly
to $D_{\alpha,\beta}$, because $\Gamma_r\Gamma_I=(-1)^{\mathrm{pos}(r,I)}\Gamma_{I\cup\{r\}}$
and $\Delta_c\Delta_J=(-1)^{\mathrm{pos}(c,J)}\Delta_{J\cup\{c\}}$ for $r\notin I$ and $c\notin J$
(with $\mathrm{pos}(r,I):=|\{a\in I:a<r\}|$, while repeated indices annihilate the corresponding derivative) supply the
exact exterior signs. Hence for every $0\le j\le n-1$,
\begin{equation}\label{eq:perm-clifford-rank}
  \frac{1}{b}\rk_{\mathbb{K}}\big(D_{\alpha,\beta}|_{A_j(\perm_n)\otimes\mathbb{K}^b}\big)
  \;=\; d_j^2 \;=\; \binom{n-1}{j}^2.
\end{equation}

For any nonzero product $F_i=\prod_{s=1}^n\ell_{is}$ (with coefficient matrices
$M_{i1},\dots,M_{in}\in K^{n\times n}$), define its generic normalized Clifford
kernel dimension
\[
  \kappa_D(F_i)
  \;:=\; \frac{1}{b}\dim_{\mathbb{K}}\ker\big(D_{\alpha,\beta}|_{B(F_i)\otimes\mathbb{K}^b}\big)
  \;=\; \min_{\alpha,\beta\in(K')^n}\frac{1}{b}\dim_{K'}\ker\big(D_{\alpha,\beta}|_{B(F_i)\otimes(K')^b}\big),
\]
where the second equality holds because the matrix entries of $D_{\alpha,\beta}$
are polynomials in $(\alpha,\beta)$, so its maximal rank over $\mathbb{K}$ is
witnessed by a single nonzero minor that remains nonzero on a nonempty Zariski
open subset of the infinite affine space $(K')^{2n}$.
Notice that $\kappa_D(F_i)$ is independent of the choice of irreducible
Clifford representation: for even $n=2k$, $\Cl_{2k}(K')\cong\Mat_{b_0}(K')$
has a unique irreducible representation up to isomorphism, while for odd
$n=2k+1$, the two non-isomorphic irreducible representations of $\Cl_{2k+1}(K')$
differ by $\gamma_n\mapsto-\gamma_n$, which is absorbed by the field
automorphism $\alpha_n\mapsto-\alpha_n$ (or $\beta_n\mapsto-\beta_n$) of
$\mathbb{K}$. For any matrix $A\in\Mat_n(K)$, write
$T_A(\alpha,\beta):=\sum_{r,c=1}^n\alpha_r\beta_c A_{rc}\Gamma_r\Delta_c$.
Under the Leibniz lift $E\otimes\mathbb{K}^b\supseteq S'\otimes\mathbb{K}^b\twoheadrightarrow B(F_i)\otimes\mathbb{K}^b$,
the operator $D_{\alpha,\beta}$ acts on $E\otimes\mathbb{K}^b$ as
$\theta(D_{\alpha,\beta})=\sum_{s=1}^n T_s(\alpha,\beta)\otimes z_s$, where
$T_s(\alpha,\beta):=T_{M_{is}}(\alpha,\beta)$.

\begin{proposition}[Universal Clifford kernel ceiling]\label{prop:clifford-cap}
For every field $K$ of characteristic zero, $n\ge 1$, and every nonzero product
$F_i=\prod_{s=1}^n\ell_{is}$, if some variable $x_{r_0 c_0}$ occurs with
nonzero coefficient in $k\ge 1$ factors $\ell_{is}$, then
\[
  \kappa_D(F_i) \;\le\; 2^{n-k}\binom{k}{\lfloor k/2\rfloor} \;\le\; 2^{n-1}.
\]
In particular, $\kappa_D(F_i)\le 2^{n-1}$ for every unrestricted nonzero
product, and $\kappa_D(F_i)\le\frac{3}{4}\cdot 2^{n-1}$ whenever some variable
occurs in at least $3$ factors.
\end{proposition}

\begin{proof}
Specialize $(\alpha,\beta)=(e_{r_0},e_{c_0})$, for which
$D_{e_{r_0},e_{c_0}}=(\Gamma_{r_0}\Delta_{c_0})\otimes\partial_{r_0 c_0}$.
Because $\Gamma_{r_0}\Delta_{c_0}$ is invertible (its square is $I_b$),
\[
  \frac{1}{b}\dim_{K'}\ker\big(D_{e_{r_0},e_{c_0}}|_{B(F_i)\otimes(K')^b}\big)
  \;=\; \dim_{K'}\ker\big(\partial_{r_0 c_0}|_{B(F_i)}\big).
\]
In the Leibniz lift $E\supseteq S'\twoheadrightarrow B(F_i)$, the scalar
operator $\partial_{r_0 c_0}$ acts nontrivially on exactly $k$ Boolean
generators and trivially on the other $n-k$, so its kernel on $E$ has dimension
$2^{n-k}\binom{k}{\lfloor k/2\rfloor}$. By upper semicontinuity of kernel
dimension, $\kappa_D(F_i)\le 2^{n-k}\binom{k}{\lfloor k/2\rfloor}$.

To see that $\binom{k}{\lfloor k/2\rfloor}\le 2^{k-1}$ for all $k\ge 1$ (and
$\le\frac{3}{4}2^{k-1}$ for $k\ge 3$), observe that for odd $k=2m+1\ge 3$ the
two equal middle binomials satisfy $2\binom{2m+1}{m}\le 2^{2m+1}-2$, while for
even $k=2m\ge 4$ Pascal's identity gives
$\binom{2m}{m}=2\binom{2m-1}{m-1}$. Moreover, $\binom{k}{\lfloor k/2\rfloor}/2^{k-1}$
is nonincreasing for $k\ge 1$, taking the values $1,1,\frac{3}{4},\frac{3}{4},\frac{5}{8},\dots$,
so $2^{n-k}\binom{k}{\lfloor k/2\rfloor}\le\frac{3}{4}\cdot 2^{n-1}$ for all
$k\ge 3$.
\end{proof}

Why can $\kappa_D(F_i)$ reach $2^{n-1}$ on Glynn products? Define the
\emph{Clifford anticommutation graph} $G_{\mathrm{anti}}(F_i)=([n],E_{\mathrm{anti}})$
by declaring $(s,t)\in E_{\mathrm{anti}}$ if and only if
$T_s(\alpha,\beta)T_t(\alpha,\beta)+T_t(\alpha,\beta)T_s(\alpha,\beta)=0$
identically over $\mathbb{K}$. Writing $A=M_{is}$ and $B=M_{it}$ and expanding
$T_A(\alpha,\beta)T_B(\alpha,\beta)+T_B(\alpha,\beta)T_A(\alpha,\beta)$ in the
polynomial ring $\Mat_b(K')[\alpha,\beta]$, all same-row and same-column cross
terms vanish identically by $\Gamma$- and $\Delta$-anticommutation, while the
coefficients of the distinct monomials $\alpha_r^2\beta_c^2$ and
$\alpha_{r_1}\alpha_{r_2}\beta_{c_1}\beta_{c_2}$ ($r_1<r_2$, $c_1<c_2$) are
$2A_{rc}B_{rc}I_b$ and
$2(A_{r_1 c_1}B_{r_2 c_2}+B_{r_1 c_1}A_{r_2 c_2}-A_{r_1 c_2}B_{r_2 c_1}-B_{r_1 c_2}A_{r_2 c_1})\Gamma_{r_1}\Gamma_{r_2}\Delta_{c_1}\Delta_{c_2}$,
respectively. Because $I_b$ and $\Gamma_{r_1}\Gamma_{r_2}\Delta_{c_1}\Delta_{c_2}$
are invertible (hence nonzero) for every $n$ of either parity,
$(s,t)\in E_{\mathrm{anti}}$ if and only if $A$ and $B$ satisfy:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item disjoint supports: $A_{rc}B_{rc}=0$ for all $r,c$; and
  \item $2\times 2$ cross-balance:
  $A_{r_1 c_1}B_{r_2 c_2}+B_{r_1 c_1}A_{r_2 c_2}=A_{r_1 c_2}B_{r_2 c_1}+B_{r_1 c_2}A_{r_2 c_1}$
  for all $r_1<r_2$ and $c_1<c_2$.
\end{enumerate}
For row-pure factors on distinct rows, (ii) holds if and only if the two row
vectors are proportional---precisely Glynn's condition. Yet the next
proposition reveals a striking subtlety: while a complete anticommutation
clique ($G_{\mathrm{anti}}=K_n$) characterizes Glynn-type products rigidly for
$n\ge 3$, full kernel inflation $\kappa_D(F_i)=2^{n-1}$ is strictly weaker and
occurs even when $E_{\mathrm{anti}}=\varnothing$.

\begin{proposition}[Anticommutation clique rigidity and free \(\mathcal{B}_r\)-module kernel law]\label{prop:clique-and-Br}
Let $K$ be a field of characteristic zero and $n\ge 2$.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Generic invertibility and $k\ge 3$ clique rigidity.} For every
  nonzero $A\in\Mat_n(K)$, the matrix $T_A(\alpha,\beta)$ lies in
  $\GL_b(\mathbb{K})$. If $n\ge 3$ and $k\ge 3$ nonzero matrices
  $A_1,\dots,A_k\in\Mat_n(K)$ have pairwise anticommuting Clifford operators
  $T_{A_1}(\alpha,\beta),\dots,T_{A_k}(\alpha,\beta)$ (equivalently, satisfy
  \textup{(i)}--\textup{(ii)} pairwise), then either $A_a=u_a v^T$
  for a single $v\neq 0$ and pairwise disjointly supported $u_a\neq 0$, or
  $A_a=u v_a^T$ for a single $u\neq 0$ and pairwise disjointly supported
  $v_a\neq 0$. In particular, for $n\ge 3$, $G_{\mathrm{anti}}(F_i)=K_n$
  (equivalently $\theta(D_{\alpha,\beta})^2=0$) holds if and only if $F_i$ is
  a proportional row-pure or column-pure (Glynn-type) product. (At $n=2$,
  non-aligned anticommuting pairs are precisely checkerboard pairs
  $A_1=a_1 E_{11}+a_2 E_{22}$, $A_2=b_1 E_{12}+b_2 E_{21}$, up to swapping
  $A_1$ and $A_2$, with both matrices nonzero and at least one having both of
  its entries nonzero.)
  \item \emph{Exact free $\mathcal{B}_r$-module kernel law for row-pure products.}
  Let $F=\prod_{s=1}^n\ell_s(X_{s,\bullet})$ be any row-pure product on distinct
  rows with nonzero row vectors $v_1,\dots,v_n\in K^n$, and let
  $r:=\dim_K\Span_K\{v_1,\dots,v_n\}\in\{1,\dots,n\}$. Then
  \[
    \kappa_D(F) \;=\; 2^{n-r}\binom{r}{\lfloor r/2\rfloor}.
  \]
  In particular, any row-pure product of column-span rank $r=2$ whose rows are
  pairwise non-proportional (such as $F=\prod_{s=1}^n(x_{s1}+s\,x_{s2})$) has
  \emph{empty} anticommutation graph $E_{\mathrm{anti}}=\varnothing$ and yet
  achieves full kernel inflation $\kappa_D(F)=2^{n-2}\binom{2}{1}=2^{n-1}$.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), if $A_{r_0 c_0}\neq 0$, specializing $\alpha=e_{r_0},\beta=e_{c_0}$
gives $T_A(e_{r_0},e_{c_0})=A_{r_0 c_0}\Gamma_{r_0}\Delta_{c_0}\in\GL_b(K')$,
so $\det T_A(\alpha,\beta)\not\equiv 0$ and $T_A\in\GL_b(\mathbb{K})$. Now
assume $n\ge 3$, $k\ge 3$, and $T_{A_1}(\alpha,\beta),\dots,T_{A_k}(\alpha,\beta)$
pairwise anticommute (so conditions~\textup{(i)}--\textup{(ii)} hold pairwise). Define a
coloring $\chi:[n]^2\to\{0,1,\dots,k\}$ by $\chi(r,c)=a$ if
$(r,c)\in S_a:=\supp(A_a)$ (disjoint by~(i)) and $0$ otherwise. Whenever
$(r_1,c_1)\in S_a$ and $(r_2,c_2)\in S_b$ with $a\neq b$, $r_1\neq r_2$, and
$c_1\neq c_2$, disjoint supports turn~(ii) into
$(A_a)_{r_1 c_1}(A_b)_{r_2 c_2}=(A_a)_{r_1 c_2}(A_b)_{r_2 c_1}+(A_b)_{r_1 c_2}(A_a)_{r_2 c_1}\neq 0$,
forcing the \emph{support rule} $\{\chi(r_1,c_2),\chi(r_2,c_1)\}=\{a,b\}$.
\begin{itemize}
  \item \emph{No L-shapes.} Suppose $\chi(r_1,c_1)=1$ and
  $\chi(r_1,c_2)=\chi(r_2,c_1)=2$. Pick any $(r,c)\in S_3$. If $r=r_1$, then
  $c\notin\{c_1,c_2\}$ and the support rule on $(r_1,c)\in S_3$ and
  $(r_2,c_1)\in S_2$ forces $\chi(r_1,c_1)\in\{2,3\}$, contradicting
  $\chi(r_1,c_1)=1$. Symmetrically $c=c_1$ is impossible. If $r\neq r_1$ and
  $c\neq c_1$, the support rule on $(r_1,c_1)\in S_1$ and $(r,c)\in S_3$ forces
  $\chi(r_1,c)=3$ or $\chi(r,c_1)=3$, reducing to the first two cases.
  \item \emph{Pairwise rectangle alignment.} Write $R_a,C_a$ for the row and
  column projections of $S_a$. For any $a\neq b$ and $(r_1,c_1)\in S_a$, the
  support rule precludes $r_1\notin R_b, c_1\notin C_b$, while the no-L-shape
  step precludes $r_1\in R_b, c_1\in C_b$. If $r_1\in R_b$ and $c_1\notin C_b$,
  applying the support rule to $(r_1,c_1)$ and every $(r_2,c_2)\in S_b$ with
  $r_2\neq r_1$ forces $\chi(r_1,c_2)=b$ and $\chi(r_2,c_1)=a$ (since
  $c_1\notin C_b$ excludes $\chi(r_2,c_1)=b$), yielding $R_b\subseteq R_a$ and
  $\{r_1\}\times C_b\subseteq S_b$. Moreover, for every $c_2\in C_b$ we have
  $c_2\notin C_a$: otherwise some $(r',c_2)\in S_a$ ($r'\neq r_1$) together
  with $(r_1,c_1)\in S_a$ and $(r_1,c_2)\in S_b$ would form a forbidden
  L-shape. Hence $C_a\cap C_b=\varnothing$, and reversing the roles of $a$ and
  $b$ at $(r_1,c_2)\in S_b$ (which satisfies $r_1\in R_a$ and $c_2\notin C_a$)
  yields $R_a\subseteq R_b$ (so $R_a=R_b$) and $\{r_1\}\times C_a\subseteq S_a$;
  repeating for every row in $R_a=R_b$ gives $S_a=R_a\times C_a$ and
  $S_b=R_b\times C_b$ (column alignment).
  Symmetrically, $c_1\in C_b, r_1\notin R_b$ gives row alignment.
  \item \emph{Global axis alignment and rank-$1$ form.} If $\{1,2\}$ were
  column-aligned ($R_1=R_2$, $C_1\cap C_2=\varnothing$) and $\{1,3\}$ were
  row-aligned ($C_1=C_3$, $R_1\cap R_3=\varnothing$), then
  $R_2\cap R_3=C_2\cap C_3=\varnothing$, contradicting pairwise alignment of
  $\{2,3\}$. Without loss of generality all pairs are row-aligned with a common
  column set $C$ and disjoint row sets $R_1,\dots,R_k$. Condition~(ii) on
  $r_1\in R_a, r_2\in R_b$ and $c_1,c_2\in C$ says all rows of all $A_a$ are
  proportional to a single vector $v$ with $\supp(v)=C$, so $A_a=u_a v^T$. When
  $k=n$, the $n$ disjoint nonempty sets $R_a\subseteq[n]$ must be singletons.
\end{itemize}

For~(2), since the $n$ row-pure factors lie on distinct rows and are linearly
independent, we have $B(F)\cong E$. Let the columns of
$U=(u_{ca})\in K^{n\times r}$ form a basis of
$\Span_K\{v_1,\dots,v_n\}$, so $v_s=\sum_{a=1}^r c_{sa} u_{\bullet,a}$ with
$\rk(C)=r$. On the second tensor factor of
$(K')^b=(K')^{b_0}\otimes(K')^{b_0}$, set
$Y_a(\beta):=\sum_{c=1}^n\beta_c u_{ca}\gamma_c\in\Mat_{b_0}(\mathbb{K})$; then
$Y_a(\beta)Y_b(\beta)+Y_b(\beta)Y_a(\beta)=2 G(\beta)_{ab}I_{b_0}$, where
$G(\beta)=U^T\operatorname{diag}(\beta_1^2,\dots,\beta_n^2)U$. By the
Cauchy--Binet formula,
\[
  \det G(\beta) \;=\; \sum_{|J|=r}(\det U_{J,*})^2\prod_{c\in J}\beta_c^2.
\]
Since $\rk_K(U)=r$, some $r\times r$ minor $\det U_{J_0,*}$ is nonzero, and
distinct monomials $\prod_{c\in J}\beta_c^2$ are linearly independent, so
$\det G(\beta)\not\equiv 0$ (with zero risk of isotropic cancellation even over
$\QQ(i)$ or $\CC$). Hence over $\overline{\mathbb{K}}$ there exists
$P\in\GL_r(\overline{\mathbb{K}})$ orthonormalizing $\{Y_a(\beta)\}$ to a
Clifford frame $e_1,\dots,e_r\in\GL_{b_0}(\overline{\mathbb{K}})$
($e_a e_b+e_b e_a=2\delta_{ab}I_{b_0}$). Putting $\tilde{C}:=CP^{-1}$ and
$A_a:=\sum_{s=1}^n \tilde{c}_{sa}\alpha_s(\gamma_s\otimes z_s)\in\End(\overline{\mathbb{K}}^{b_0}\otimes E)$,
the operator $D_{\alpha,\beta}$ on
$V:=(\overline{\mathbb{K}}^{b_0}\otimes E)\otimes\overline{\mathbb{K}}^{b_0}\cong B(F)\otimes\overline{\mathbb{K}}^b$
splits as $D_{\alpha,\beta}=\sum_{a=1}^r D_a$ with $D_a:=A_a\otimes e_a$.
Because $\gamma_s\otimes z_s$ pairwise anticommute and square to zero, we have
$A_a A_b+A_b A_a=0$ for all $a,b$, whence $D_a^2=A_a^2\otimes e_a^2=0$ and
$D_a D_b=(-A_b A_a)\otimes(-e_b e_a)=D_b D_a$ for $a\neq b$.

Thus $t_a\mapsto D_a$ gives $V$ a graded
module structure over the $r$-variable Boolean ring
$\mathcal{B}_r:=\overline{\mathbb{K}}[t_1,\dots,t_r]/(t_a^2)$, on which
$D_{\alpha,\beta}$ acts as multiplication by $t_1+\dots+t_r$. Pick an
$r$-subset $I\subseteq[n]$ with $\det(\tilde{C}_{I,*})\neq 0$ and put
$W_0:=\Span\{z_T:T\subseteq I^c\}\otimes\overline{\mathbb{K}}^b$
($\dim W_0=2^{n-r}b$). The $\mathcal{B}_r$-module homomorphism
$\Psi:\mathcal{B}_r\otimes W_0\to V$,
$t_S\otimes w\mapsto(\prod_{a\in S}D_a)(w)$ links two spaces of equal dimension
$2^n b$. On any $w=\sum_{T\subseteq I^c} z_T\otimes w_T\in W_0$
($w_T\in\overline{\mathbb{K}}^{b_0}\otimes\overline{\mathbb{K}}^{b_0}$),
expanding $D_1\cdots D_r=(A_1\cdots A_r)\otimes(e_1\cdots e_r)$ yields terms
indexed by $r$-subsets $S'\subseteq[n]$ and $T'\subseteq I^c$; for any fixed
$T\subseteq I^c$, the equality $S'\sqcup T'=I\sqcup T$ forces
$T'\subseteq(I\sqcup T)\cap I^c=T$ and $|T'|=|I\sqcup T|-r=|T|$, hence
$T'=T$ and $S'=I$. Therefore the $z_{I\sqcup T}$-component of
$(D_1\cdots D_r)(w)$ equals
$\det(\tilde{C}_{I,*})(\prod_{s\in I}\alpha_s)(\gamma_I\otimes e_1\cdots e_r)w_T$,
where $\gamma_I=\gamma_{i_1}\cdots\gamma_{i_r}$ in increasing order. Since
$\det(\tilde{C}_{I,*})\neq 0$ and every $\gamma_s,e_a$ is invertible,
$D_1\cdots D_r$ is injective on $W_0$. If
$0\neq u=\sum_S t_S\otimes w_S\in\ker\Psi$, picking a minimal subset $S_0$
with $w_{S_0}\neq 0$ and multiplying by $t_{S_0^c}$ gives
$0=\Psi(t_{S_0^c}u)=(D_1\cdots D_r)(w_{S_0})$, contradiction. Therefore
$V\cong\mathcal{B}_r\otimes W_0$ is a free $\mathcal{B}_r$-module of rank
$2^{n-r}b$, and since $\dim\ker((t_1+\dots+t_r)|_{\mathcal{B}_r})=\binom{r}{\lfloor r/2\rfloor}$,
we obtain $\kappa_D(F)=2^{n-r}\binom{r}{\lfloor r/2\rfloor}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:clifford}]
The universal kernel bounds are Proposition~\ref{prop:clifford-cap}. For any
unrestricted decomposition $\perm_n=\sum_{i=1}^m F_i$, apply the telescoping
argument of Proposition~\ref{prop:single-telescope} to the short exact sequence
$0\to U\otimes\mathbb{K}^b\to W\otimes\mathbb{K}^b\to A(\perm_n)\otimes\mathbb{K}^b\to 0$
under the generic biaxial Clifford operator $D_{\alpha,\beta}$. Dividing by
$b$ and substituting~\eqref{eq:perm-clifford-rank} together with
$\dim_K A_j(\perm_n)=C_j^2$ gives
\[
  \sum_{i=1}^m \kappa_D(F_i)
  \;\ge\; \frac{1}{b}\dim_{\mathbb{K}}\ker\big(D_{\alpha,\beta}|_{W\otimes\mathbb{K}^b}\big)
  \;\ge\; \sum_{j=0}^n C_j^2 - \sum_{j=0}^{n-1} d_j^2
  \;=\; \binom{2n}{n}-\binom{2n-2}{n-1},
\]
proving~(1) (and showing that if every $\kappa_D(F_i)\le\Cmid$, then $m>2^{n-1}$
by Theorem~\ref{thm:alln-det}). For~(2), suppose $m\le G_n=2^{n-1}$. Using
$\kappa_D(F_i)\le G_n$ for the $m_>(n)$ summands with $\kappa_D(F_i)>\Cmid$
and $\kappa_D(F_i)\le\Cmid$ for the remaining $m-m_>(n)$ summands yields
\[
  \binom{2n}{n}-\binom{2n-2}{n-1}
  \;\le\; m_>(n)\,G_n + (G_n - m_>(n))\,\Cmid
  \;=\; G_n\Cmid + m_>(n)(G_n - \Cmid).
\]
Rearranging and taking ceilings proves~\eqref{eq:forced-count}. By Stirling's
formula, $\binom{2n}{n}-\binom{2n-2}{n-1}=(\frac{3}{4}+O(n^{-1}))4^n/\sqrt{\pi n}$
and $G_n\Cmid=(\frac{1}{\sqrt{2}}+O(n^{-1}))4^n/\sqrt{\pi n}$, while
$G_n-\Cmid=2^{n-1}(1-2\sqrt{2/(\pi n)}+O(n^{-1}))$, so
\[
  \frac{\binom{2n}{n}-\binom{2n-2}{n-1}-G_n\Cmid}{G_n-\Cmid}
  \;=\; \frac{3-2\sqrt{2}}{\sqrt{\pi n}}\,2^{n-1}\!\left(1+O(n^{-1/2})\right). \qedhere
\]
\end{proof}

\begin{remark}[Baseline collapse and non-necessity of anticommutation]
By Proposition~\ref{prop:clique-and-Br}(2), any row-pure product with linearly
independent columns (such as the diagonal product $x_{11}\cdots x_{nn}$, $r=n$)
has $\kappa_D=\Cmid$; in general, if $F_i$ has linearly independent factors
whose matrices $T_1,\dots,T_n$ pairwise commute, equating the polynomial
coefficients of $\alpha_r^2\beta_{c_1}\beta_{c_2}$ and
$\alpha_{r_1}\alpha_{r_2}\beta_c^2$ in $[T_s,T_t]=0$ forces $M_{i1},\dots,M_{in}$
to be proportional on every row and column (hence on every connected component
of the bipartite support graph $\bigcup_s\supp(M_{is})$); linear independence
of $M_{i1},\dots,M_{in}$ then leaves exactly $n$ disjoint $1\times 1$
components $(r_q,c_q)$, so every $T_s$ lies in the commutative span of the $n$
pairwise commuting involutions $\Gamma_{r_q}\Delta_{c_q}$, which are
simultaneously diagonalizable over $K'$ with nonzero eigenvalues
$\sum_q\varepsilon_q c_{sq}\alpha_{r_q}\beta_{c_q}\in\mathbb{K}^\times$ on each
eigenspace, giving $\kappa_D(F_i)=\Cmid$ (whereas
dependent commuting factors such as $x_{11}^n$ can have strictly smaller kernel
$\kappa_D=1<\Cmid$). Theorem~\ref{thm:clifford}(2) forces every length-$\le 2^{n-1}$
decomposition of $\perm_n$ to contain at least $m_>(n)$ inflated-kernel
summands (for example, $m_>(10)\ge 28$ and $m_>(11)\ge 85$). However, as
Proposition~\ref{prop:clique-and-Br}(2) demonstrates via
$F=\prod_{s=1}^n(x_{s1}+s\,x_{s2})$, the condition $\kappa_D(F_i)>\Cmid$ does
\emph{not} by itself force a summand to possess anticommuting factor pairs.
\end{remark}

\subsection*{Limitations and open problems}

Four concrete limitations and open problems emerge directly from our methods:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Exact Chow rank of $\det_4$.} Does $\chow_K(\det_4)$ equal $10$,
  $11$, or $12$ over characteristic zero? Since $R_{\CC}(\det_4)=\br_{\CC}(\det_4)=12$~\cite{KimJuKim,HanJuKimBorder},
  determining whether $\chow_{\CC}(\det_4)<12$ asks directly whether mixing
  rows and columns strictly reduces the length of $\det_4$ below its tensor rank.
  \item \emph{Asymptotic unrestricted ratio for $\det_n$.} Theorem~\ref{thm:alln-det}
  gives $\chow_K(\det_n)/2^{n-1}\ge\frac{3}{2\sqrt{2}}-o(1)\approx 1.06066$,
  while Theorem~\ref{thm:dominant} raises the ratio to $\frac{3}{2}$ for
  rank-one dominant decompositions. Can the unrestricted lower bound be pushed
  past $\frac{3}{2\sqrt{2}}$ (toward $\frac{3}{2}$, or to a superexponential
  growth rate in $n$) by bounding the defect of general non-dominant subspaces
  or generalizing the $\pi_\Lambda$ projection?
  \item \emph{Unrestricted border Chow rank of $\det_4$.} Because the
  single-operator telescope does not pass to the Zariski closure
  (Remark~\ref{rem:zero-slot}), the unrestricted border Chow rank
  $\bchow_{\CC}(\det_4)$ remains open below the tensor border rank
  $\br_{\CC}(\det_4)=12$~\cite{HanJuKimBorder} (whereas middle catalecticants
  yield $\bchow_K(\det_4)\ge 6$, leaving $6\le\bchow_{\CC}(\det_4)\le 12$ open).
  \item \emph{Positive characteristic.} Our proofs assume $\operatorname{char}(K)=0$ so that ordinary partial derivatives faithfully realize apolarity on arbitrary summands $B(F_i)$ and the Boolean raising operator has maximal rank between consecutive degrees. In characteristic $2$, $\det_n=\perm_n$. Over fields of odd prime characteristic $p\ge 3$, the complementary-minor exterior-algebra description of $A(\det_n)$ persists (since $\det_n$ is square-free and $2\neq 0$), whereas for arbitrary summands ordinary differentiation can fail to capture full apolarity in the presence of $p$-th powers (requiring a divided-power formulation in general) and the Boolean raising operator can fail to have maximal rank in small odd characteristic (for instance $(z_1+\dots+z_n)^p=0$ produces nontrivial kernel elements once $n\ge 2p-1$). Determining for which pairs $(n,p)$ the strict separation $\chow_K(\det_n)>2^{n-1}$ persists remains open.
\end{enumerate}

\appendix

\section{Mixed Forms \texorpdfstring{\(\perm_n+\lambda\det_n\)}{perm n + lambda det n} and \texorpdfstring{\(\perm_{A_4}\)}{perm A4}}\label{sec:mixed}

We now apply Proposition~\ref{prop:single-telescope} to linear combinations
$f_\lambda:=\perm_n+\lambda\det_n$ ($\lambda\in K^\times$) and settle all four
ranks of $\perm_{A_4}$.

\begin{proof}[Proof of Theorem~\ref{thm:mixed}]
Fix $n\ge 4$ and $\lambda\in K^\times$. Any differential monomial repeating a
row or column annihilates $f_\lambda$. For any $j$-subsets
$I,J\subseteq\{1,\dots,n\}$ and any bijection $\pi:I\to J$ (taking
$\operatorname{sgn}(\pi)$ with respect to the increasing orders on $I$ and
$J$), differentiating $f_\lambda$ along $\prod_{r\in I}\partial_{r,\pi(r)}$ yields
$\perm(X_{I^c,J^c})+\lambda\varepsilon(I,J)\operatorname{sgn}(\pi)\det(X_{I^c,J^c})$,
where $\varepsilon(I,J)=(-1)^{\sum_{a\in I}a+\sum_{b\in J}b}$. Distinct complementary submatrices
$X_{I^c,J^c}$ have disjoint monomial supports, so nonzero derivatives corresponding to
different pairs $(I,J)$ are linearly independent.
\begin{itemize}
  \item For $j\in\{0,1,n-1,n\}$, each block $(I^c,J^c)$ contributes a
  $1$-dimensional derivative space (at $j=n-1,n$, submatrices of size $\le 1$
  satisfy $\perm=\det$; at $j=0,1$, there is only one derivative per pair
  $(I,J)$, and at $j=n-1$ when $\lambda=\pm 1$, choosing a bijection $\pi$ of
  the surviving parity gives $2x_{rc}$, spanning $\langle x_{rc}\rangle$). Thus
  $\dim_K A_j(f_\lambda)=C_j^2$.
  \item For $2\le j\le n-2$, both $j\ge 2$ and $n-j\ge 2$, so we may choose
  both an even and an odd bijection $I\to J$, obtaining
  $\perm(X_{I^c,J^c})\pm\lambda\det(X_{I^c,J^c})$. Since $\lambda\neq 0$ and
  $\operatorname{char}K=0$, these two polynomials are linearly independent and
  span $\langle\perm(X_{I^c,J^c}),\det(X_{I^c,J^c})\rangle$. Hence
  $\dim_K A_j(f_\lambda)=2C_j^2$.
\end{itemize}
Summing over $0\le j\le n$ gives
$\dim_K A(f_\lambda)=2\binom{2n}{n}-2-2n^2$.

Next, for any $L=L_{\alpha,\beta}\in\mathcal{C}_2(\det_n)$, the canonical
$S$-module maps
\[
  A(\perm_n)\oplus A(\det_n)
  \;\hookleftarrow\; S/\big(\Ann_S(\perm_n)\cap\Ann_S(\det_n)\big)
  \;\twoheadrightarrow\; A(f_\lambda)
\]
imply that for every $0\le j\le n-1$,
\[
  \rk\big(L|_{A_j(f_\lambda)}\big)
  \;\le\; \min\Big(\dim_K A_j(f_\lambda),\,\dim_K A_{j+1}(f_\lambda),\,
  \rk(L|_{A_j(\perm_n)}) + \rk(L|_{A_j(\det_n)})\Big).
\]
Since $\rk(L|_{A_j(\perm_n)})\le\min(C_j,C_{j+1})^2$ and
$\rk(L|_{A_j(\det_n)})=d_j^2$, while $d_j<\min(C_j,C_{j+1})$ for all inner
layers $1\le j\le n-2$, the bound simplifies to $\min(C_j,C_{j+1})^2+d_j^2$ for
$2\le j\le n-3$, and to $1,n^2,n^2,1$ at the four boundary transitions
$j=0,1,n-2,n-1$. Using the identity
$\sum_{j=0}^{n-1}\min(C_j,C_{j+1})^2=\binom{2n}{n}-\Cmid^2$ (valid in both
parities) and $\sum_{j=0}^{n-1}d_j^2=\binom{2n-2}{n-1}$, subtracting the
boundary corrections at $j=0,1,n-2,n-1$ gives
\begin{align*}
  \rho_{\mathcal{C}}(f_\lambda)
  &\;\le\; \big(\binom{2n}{n}-\Cmid^2\big) + \binom{2n-2}{n-1}
  - (1+1-1) - (n^2+(n-1)^2-n^2)\\
  &\qquad - (n^2+(n-1)^2-n^2) - (1+1-1)\\
  &\;=\; \binom{2n}{n}+\binom{2n-2}{n-1}-\Cmid^2-2-2(n-1)^2.
\end{align*}
Subtracting this from $\dim_K A(f_\lambda)=2\binom{2n}{n}-2-2n^2$ yields the
numerator $\binom{2n}{n}-\binom{2n-2}{n-1}+\Cmid^2-(4n-2)$, and
Proposition~\ref{prop:single-telescope} proves~\eqref{eq:mixed-bound}.

Finally, for $\perm_{A_4}=\frac{1}{2}(\perm_4+\det_4)$, the upper bound
$R_K(\perm_{A_4})\le 12$ is immediate because $\perm_{A_4}$ is a sum of $12$
even-permutation monomials. For the lower bound on the border Chow rank, we
need only the middle catalecticant: every degree-$4$ product $F_i$ satisfies
$\dim_K\partial^2 F_i\le\binom{4}{2}=6$, so by lower semicontinuity of matrix
rank every form $f$ in the $m$-th Chow secant variety satisfies
$\dim_K\partial^2 f\le 6m$. Since $\dim_K A_2(\perm_{A_4})=2\binom{4}{2}^2=72$,
we obtain $\bchow_K(\perm_{A_4})\ge 72/6=12$, locking all four ranks at $12$.
\end{proof}

\section{Higher-Order Positive-Defect Obstructions and Companion Verification}\label{sec:script}

We return to the $\gamma^*$-filtration of Sections~\ref{sec:filtration}--\ref{sec:det4} to ask whether positive
defects vanish at higher orders or whether non-dominant obstructions persist
for all $n$. The next proposition gives explicit positive-defect witnesses for
all multiples of $4$ as well as at $n=6$.

\begin{proposition}[Positive-defect obstructions at \(n=4k\) and \(n=6\)]\label{prop:gen-obstructions}
Let $K$ be any field of characteristic zero.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item For $n=2m$ ($m\ge 2$), equip $E$ with the monomial bilinear form
  $\langle z_S,z_T\rangle:=\delta_{S,T}$, and let $P_{\mathrm{swap}}:E_m\to E_m$
  be the complement involution $P_{\mathrm{swap}}(z_S):=z_{S^c}$. On the
  irreducible Specht module
  $S^{(m,m)}=\ker(\mu_{\mathbf{1}}^*:E_m\to E_{m-1})=\im(\mu_{\mathbf{1}})^\perp$,
  $P_{\mathrm{swap}}$ acts as the scalar $(-1)^m$. Consequently, for any
  product $F=\prod_{s=1}^{2m} x_{r_s c_s}$ of $2m$ distinct matrix variables
  (so $B(F)\cong E$) and any complementary pair
  $\{S,S^c\}$ ($|S|=m$) whose row and column variable multisets agree on $S$
  and $S^c$, we have $z_S - (-1)^m z_{S^c}\in\Igen=\bigcap_{v\in\mathcal{V}^\circ}\im(\mu_v:E_{m-1}\to E_m)$.
  \item For every $k\ge 1$ ($n=4k$), the $k$-fold block product and the
  $2\times 2k$ grid product
  \[
    B_{2\times 2}^{\otimes k}
    \;:=\; \prod_{a=1}^k(x_{2a-1,2a-1}x_{2a-1,2a}x_{2a,2a-1}x_{2a,2a}),\qquad
    B_{2\times 2k} \;:=\; \prod_{r=1}^2\prod_{c=1}^{2k} x_{rc}
  \]
  have strictly positive $\gamma^*$-defects:
  \[
    \Lambda_{\gamma^*}\!\big(B(B_{2\times 2}^{\otimes k})\big)
    \;\ge\; \frac{2^{k-1}}{2k\binom{4k}{2k}} \;>\; 0,\qquad
    \Lambda_{\gamma^*}\!\big(B(B_{2\times 2k})\big)
    \;\ge\; \frac{\binom{2k}{k}}{4k\binom{4k}{2k}} \;>\; 0.
  \]
  \item Positive defect also occurs when $m$ is odd: at $n=6$ ($m=3$), the
  bipartite $6$-cycle product $F=x_{11}x_{12}x_{22}x_{23}x_{33}x_{31}$
  satisfies $z_{135}+z_{246}\in\Igen$ and hence
  $\Lambda_{\gamma^*}(B(F))\ge\frac{1}{15}-\frac{1}{20}=\frac{1}{60}>0$.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), work in the formal power-series algebra $E[[t]]$ over $\operatorname{char}(K)=0$ and write $z(\mathbf{1}):=\sum_{r=1}^{2m}z_r$. Since $z_r^2=0$, we have $1\pm tz_r=\exp(\pm tz_r)$, and because the generators $z_r$ commute,
\[
  \prod_{r\in S}(1+tz_r)
  \;=\; \exp\!\Bigl(t\sum_{r\in S}z_r\Bigr)
  \;=\; \exp\bigl(tz(\mathbf{1})\bigr)\prod_{r\in S^c}(1-tz_r).
\]
Every positive power of $z(\mathbf{1})$ lies in the principal ideal $(z(\mathbf{1}))$, so extracting the coefficient of $t^m$ yields $z_S-(-1)^m z_{S^c}\in z(\mathbf{1})E_{m-1}=\im(\mu_{\mathbf{1}}:E_{m-1}\to E_m)$ for every $m$-subset $S$. Because $P_{\mathrm{swap}}$ is self-adjoint with respect to $\langle\cdot,\cdot\rangle$, every $w\in\ker(\mu_{\mathbf{1}}^*)=\im(\mu_{\mathbf{1}})^\perp$ (using only this kernel characterization, without invoking Specht-module irreducibility) satisfies $\langle P_{\mathrm{swap}}w-(-1)^mw,\,z_S\rangle=\langle w,\,z_{S^c}-(-1)^m z_S\rangle=-(-1)^m\langle w,\,z_S-(-1)^m z_{S^c}\rangle=0$ for all $S$, proving $P_{\mathrm{swap}}|_{S^{(m,m)}}=(-1)^m\mathrm{id}$. Undoing the
diagonal rescaling $\tilde{z}_s=v_s z_s$ on $\mathcal{V}^\circ$, the balanced
multiset hypothesis $\prod_{s\in S}v_s=\prod_{s\in S^c}v_s$ yields
$z_S-(-1)^m z_{S^c}\in\im(\mu_v)$ for every $v\in\mathcal{V}^\circ$.

For~(2) and~(3), note that in each product all $2m$ variables are distinct, so
$B(F)\cong E$. Whenever $N_m\subseteq\Igen$ has dimension $d$ in the middle
layer $E_m$ ($n=2m$), taking $X_j=E_j$ for $m-1\le j\le 2m-1$ and $N_t=E_t$ for
$m+1\le t\le 2m$ satisfies all $J_{t-j}X_j\subseteq N_t$ and lowers the rank
at $j=m-1$ to at most $C_{m-1}-d$ on the Zariski-dense open set
$\mathcal{V}^\circ$, hence $\rho_{m-1}\le C_{m-1}-d$ on all of $\mathcal{V}$ by
lower semicontinuity of rank. Every other layer term $T_j$ ($j\neq m-1$)
vanishes individually ($0$ for $j\le m-2$, and $1-1=0$ for $j\ge m$), leaving
\[
  T_{m-1}
  \;=\; 1 - \frac{d}{C_m} - \frac{C_{m-1}-d}{C_{m-1}}
  \;=\; d\left(\frac{1}{C_{m-1}}-\frac{1}{C_m}\right)
  \;=\; \frac{d}{m\binom{2m}{m}}.
\]
For $B_{2\times 2}^{\otimes k}$ ($m=2k$), picking one diagonal from each of the
$k$ blocks yields $d=2^{k-1}$ disjoint complementary pairs; for $B_{2\times 2k}$,
splitting the $2k$ columns into two equal halves yields $d=\frac{1}{2}\binom{2k}{k}$
disjoint pairs. For the $6$-cycle $x_{11}x_{12}x_{22}x_{23}x_{33}x_{31}$
($m=3$), the two perfect matchings $S=\{1,3,5\}$ (entries $x_{11},x_{22},x_{33}$)
and $S^c=\{2,4,6\}$ (entries $x_{12},x_{23},x_{31}$) have identical row and
column products $\alpha_1\alpha_2\alpha_3\beta_1\beta_2\beta_3$, giving $d=1$
and $\Lambda_{\gamma^*}(B(F))\ge\frac{1}{3\binom{6}{3}}=\frac{1}{60}$.
\end{proof}

\begin{remark}
While the explicit witness lower bounds in Proposition~\ref{prop:gen-obstructions}(2)
have magnitudes $\Theta(k^{-1/2}8^{-k})$ and $\Theta(k^{-1}4^{-k})$, they are
lower bounds on $\Lambda_{\gamma^*}$ and do not by themselves upper-bound the
maximum defect over all non-dominant subspaces at $n\ge 5$. Lifting the
unrestricted asymptotic ratio $\chow_K(\det_n)/2^{n-1}$ above
$\frac{3}{2\sqrt{2}}$ therefore remains an open problem.
\end{remark}

\begin{remark}[Reproducibility and companion verification]
Although every proof in this paper is computer-free and self-contained (modulo
standard Segre and quadric surface facts in Lemma~\ref{lem:segre}), a
standalone zero-floating-point Python script (\texttt{anc/verify\_det\_chow\_rank.py}, bundled with the source archive and mirrored upon release at \url{https://github.com/2604714984-prog/permanent-chow-rank-artifacts})
accompanies the manuscript to cross-check all numerical sequences in
Table~\ref{tab:values} ($n=2,\dots,12$, extended in code through $n=15$), the apolar rank calculations for
$\det_2,\det_3,\det_4$ and $\perm_{A_4}$, the zero-slot negative controls of
Remark~\ref{rem:zero-slot}, the dual identity of
Proposition~\ref{prop:lp-barrier}, the derived $4\times 3$ matrices and
explicit $3\times 3$ determinants ($4$ and $12$) in Lemma~\ref{lem:low-height},
the $\pi_\Lambda$ dimensions over $\QQ(i)$ in Theorem~\ref{thm:det4} and
even-parity subgroup spectrum on $B_{2\times 2}$, the Specht involution,
$n=6$ six-cycle $\mu_v$ matrix, and $B_{2\times 2}^{\otimes k}$/$B_{2\times 2k}$
witnesses in Proposition~\ref{prop:gen-obstructions}, and the biaxial Clifford
kernel law of Proposition~\ref{prop:clique-and-Br} at $n=3$ over $\QQ(i)$
(including a genuinely isotropic column span).
\end{remark}

\section*{Provenance}

This work was conceived, directed, and organized by the author, with OpenAI Codex and Google Gemini serving as research assistants for technical exploration, verification scripting, and copy-editing. All mathematical claims, proofs, and computational certificates were independently verified by the author, who takes full responsibility for the manuscript and its disclosures. The companion standalone exact verification script (\texttt{anc/verify\_det\_chow\_rank.py}) is bundled with the source archive and mirrored upon release at \url{https://github.com/2604714984-prog/permanent-chow-rank-artifacts}.

\end{document}